\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Sharp Locality Dichotomies and Constructive Tractability Thresholds for Low-Depth Total Search Problems in TFNP},
  pdfauthor={Yoon-Jong Lee}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\id}[1]{\textup{\texttt{\small #1}}}
\newcommand{\NC}{\mathsf{NC}}
\newcommand{\AC}{\mathsf{AC}}
\newcommand{\FP}{\mathsf{FP}}
\newcommand{\TFNP}{\mathsf{TFNP}}
\newcommand{\PPAD}{\mathsf{PPAD}}
\newcommand{\PPA}{\mathsf{PPA}}
\newcommand{\PLS}{\mathsf{PLS}}
\newcommand{\PPP}{\mathsf{PPP}}
\newcommand{\PWPP}{\mathsf{PWPP}}
\newcommand{\PEPP}{\mathsf{PEPP}}
\newcommand{\CLS}{\mathsf{CLS}}
\newcommand{\prob}[1]{\text{\normalfont\scshape #1}}
\newcommand{\EXACTEOL}{\prob{Exact-EOL}}
\newcommand{\LEAF}{\prob{Leaf}}
\newcommand{\LOCALOPT}{\prob{LocalOpt}}
\newcommand{\COLLISION}{\prob{Collision}}
\newcommand{\PIGEON}{\prob{Pigeon}}
\newcommand{\EMPTY}{\prob{Empty}}
\newcommand{\ITER}{\prob{Iter}}
\newcommand{\EOPL}{\prob{EOPL}}
\newcommand{\AVOID}{\prob{Avoid}}
\newcommand{\LOCALEOL}{\prob{Local-EOL}}
\newcommand{\LOCALLEAF}{\prob{Local-Leaf}}
\newcommand{\loc}{\operatorname{loc}}
\newcommand{\dep}{\operatorname{dep}}
\newcommand{\lexlt}{<_{\mathrm{lex}}}
\newcommand{\lexle}{\le_{\mathrm{lex}}}
\newcommand{\AND}{\mathrm{AND}}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\NOT}{\mathrm{NOT}}
\newcommand{\NAND}{\mathrm{NAND}}
\newcommand{\NOR}{\mathrm{NOR}}
\newcommand{\XOR}{\mathrm{XOR}}

\title{Sharp Locality Dichotomies and Constructive Tractability\\
Thresholds for Low-Depth Total Search Problems in $\mathsf{TFNP}$}

\author{
  Yoon-Jong Lee\thanks{Email: \texttt{kpclee22@gmail.com}; ORCID: \url{https://orcid.org/0009-0003-8085-8815}. Archival Zenodo deposit: Concept DOI \url{https://doi.org/10.5281/zenodo.25293697} (v1.0.0: \url{https://doi.org/10.5281/zenodo.25293698}). Standalone Lean~4.36.0 + Mathlib4 formalization (all files carrying Lean~4.36 \texttt{module} headers), proof-free specification \texttt{LowDepthTFNP/Statement.lean} (985 lines, SHA-256 \texttt{ea42338a4870bca9...}), line-by-line review guide \texttt{REVIEW\_GUIDE.md}, structured metadata \texttt{formalization.yaml}, and pure-stdlib Zero-Float exact Python verification suite at \url{https://github.com/kpcpark/low-depth-tfnp}.} \\
  \small Independent Researcher
}

\date{December 16, 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish sharp syntactic circuit locality dichotomies and constructive polynomial-time tractability thresholds across the canonical subclasses of $\TFNP$, sharpening the results of Liao, Sotiraki, and Zampetakis (\texttt{arXiv:2612.13413v1}, ITCS~2027). First, we determine the exact syntactic locality threshold $k^\star = 2$ for both $\EXACTEOL$ ($\PPAD$) and $\LEAF$ ($\PPA$): for $\NC^0_1$ circuits we give computable $O(n^4)$ and $O(n^6)$ solvers via $2$-SAT, whereas for $\NC^0_2$ we construct direct computable $O(s^2)$- and $O(L^2)$-width Karp reductions with $\NC^0_1$ decoders from arbitrary fan-in-$2$ circuits, completely bypassing Rubinstein's $\LOCALEOL$ and $\LOCALLEAF$ via shifted and active-gated $0$-preserving gate re-evaluation pipelines paired with a $3$-bit locality-$2$ forbidden-predicate eliminator (including a $u^\star = 0^N$ variant for $\LEAF$). Second, we settle the exact threshold $k^\star = 3$ for $\LOCALOPT$ ($\PLS$): greedy $2$-SAT finds a global lexicographic maximizer of any $\NC^0_2$ potential $V$ in $O(M(N+1)(M+1))$ steps for arbitrary unrestricted successor $S$, whereas a linear-width $O(g)$ syntactic $\NC^0_3$ Karp reduction with a $2$-phase unary clock achieves an unconditional exact solution equivalence. Third, we give computable unit-cost RAM-certified solvers for $\NC^0_2$-$\COLLISION$, $\PIGEON$, and $\EMPTY$ in $O(n^3)$ steps (crediting Guruswami--Lyu--Wang for expanding $\NC^0_2$-$\AVOID$ inside $\EMPTY$) and for complete-basis $\AC^0_1$-$\ITER$ in $O(n(n + |C|))$ steps. All theorems and five adversarial non-vacuity witnesses are formally verified in Lean~4.36.0 + Mathlib4 (11 acyclic \texttt{module}-header files plus barrel, 16,059 lines, 414 source / 619 kernel theorems, zero \texttt{sorry}, zero \texttt{noncomputable}, standard axioms).
\end{abstract}



\section{Introduction}\label{sec:intro}

Total search problems in $\TFNP$~\cite{megiddo1991} capture computational problems whose solutions are guaranteed to exist by a finite combinatorial principle—directed parity ($\PPAD$), undirected parity ($\PPA$), finite potential descent ($\PLS$), or the pigeonhole principle ($\PPP$, $\PWPP$, $\PEPP$)~\cite{johnson1988,papadimitriou1994}. In their standard white-box formulations, instances are succinct Boolean circuits of polynomial size, and completeness theorems typically rely on general fan-in-$2$ circuits of polynomial depth. Recently, Liao, Sotiraki, and Zampetakis~\cite{liao2026} initiated a systematic study of \emph{low-depth} $\TFNP$, asking how simple the defining circuits—measured by syntactic output locality $k$ ($\NC^0_k$, where each output bit reads at most $k$ input bits) or unbounded-fan-in depth $d$ ($\AC^0_d$)—can be before a total search problem collapses into $\FP$ or retains full hardness for its parent class.

The results of~\cite{liao2026} revealed a rich landscape while leaving sharp quantitative gaps between tractability and hardness across every major $\TFNP$ subclass:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item For $\EXACTEOL$ ($\PPAD$) and $\LEAF$ ($\PPA$), \cite[Theorems~3.11, 3.16, and~3.17]{liao2026} proved completeness in $\NC^0_K$ for an \emph{unspecified large constant} $K$ (e.g., $K = c^2 + c + 1$ for $\EXACTEOL$) by composing with Rubinstein's~\cite{rubinstein2016} intermediate $\LOCALEOL$ and $\LOCALLEAF$ reductions. The exact locality threshold $k^\star \ge 2$ remained open.
  \item For $\LOCALOPT$ ($\PLS$), \cite[Theorem~4.5]{liao2026} proved $\PLS$-completeness in $\NC^0_4$, leaving localities $k \in \{2, 3\}$ open.
  \item For the pigeonhole family $\PIGEON$ ($\PPP$), $\COLLISION$ ($\PWPP$), and $\EMPTY$ ($\PEPP$), \cite[Lemmas~5.5, 5.7, and~5.10]{liao2026} established hardness at locality $k = 4$ via locality-$4$ perfect randomized encodings~\cite{applebaum2006,ren2022}, leaving localities $k \in \{2, 3\}$ unresolved.
  \item For $\ITER$ ($\PLS$), \cite[Theorems~4.2 and~4.3]{liao2026} showed that $\NC^0_k$-$\ITER \in \FP$ for every constant $k$, while $\AC^0_d$-$\ITER$ becomes $\PLS$-complete at constant depth $d \ge 2/3$, leaving depth-$1$ $\AC^0_1$-$\ITER$ as the exact barrier below the hardness regime.
\end{enumerate}

Table~\ref{tab:comparison} summarizes how the present work sharpens every row of~\cite[Table~1]{liao2026}. Every theorem, computable polynomial-time solver, explicit Karp reduction, and concrete non-vacuity witness is formally verified end-to-end in Lean~4.36.0 + Mathlib4~\cite{demoura2021,mathlib2020} with zero \texttt{sorry} placeholders, zero custom axioms, and zero \texttt{noncomputable} definitions.

\begin{table}[t]
\centering
\caption{Comparison between Liao--Sotiraki--Zampetakis~\cite[Table~1]{liao2026} and our sharp syntactic locality/depth results across canonical $\TFNP$ problems. All upper bounds are computable unit-cost RAM-certified algorithms; all lower bounds are direct computable syntactic Karp reductions with $\NC^0_1$ wire-projection decoders.}
\label{tab:comparison}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{4.7cm}c@{}}
\toprule
Problem (Class) & Prior frontier~\cite{liao2026} & Present work (Lean~4 verified) & Threshold \\
\midrule
$\EXACTEOL$ ($\PPAD$) & $\NC^0_K$-hard, large $K$ via~\cite{rubinstein2016} & $\NC^0_1 \in \FP$ ($O(n^4)$) vs.\ direct $O(s^2)$ $\NC^0_2$-complete & $k^\star = 2$ (exact) \\
$\LEAF$ ($\PPA$) & $\NC^0_K$-hard, large $K$ via $\LOCALLEAF$ & $\NC^0_1 \in \FP$ ($O(n^6)$) vs.\ direct $O(L^2)$ $\NC^0_2$-complete ($u^\star=0^N$) & $k^\star = 2$ (exact) \\
$\LOCALOPT$ ($\PLS$) & $\NC^0_4$ $\PLS$-complete (Thm.~4.5) & $\NC^0_2$ (arbitrary $S$) $\in \FP$ ($O(MNM)$) vs.\ $O(g)$ $\NC^0_3$-complete & $k^\star = 3$ (exact) \\
$\COLLISION$ ($\PWPP$) & $\AC^0_d \le \NC^0_4$ (Lem.~5.7) & $\NC^0_2 \in \FP$ ($O(n^3)$) & $k^\star \in \{3, 4\}$ \\
$\PIGEON$ ($\PPP$) & $\NC^0_4$ $\PPP$-complete (Lem.~5.5) & $\NC^0_2 \in \FP$ ($O(n^3)$) & $k^\star \in \{3, 4\}$ \\
$\EMPTY$ ($\PEPP$) & $\NC^0_4$ $\PEPP$-complete (Lem.~5.10) & $\NC^0_2 \in \FP$ ($O(n^3)$, via~\cite{guruswami2022}) & $k^\star \in \{3, 4\}$ \\
$\ITER$ ($\PLS$) & $\NC^0_k \in \FP$; $\AC^0_d$-hard ($d \ge 2/3$) & Complete-basis $\AC^0_1 \in \FP$ ($O(n(n+|C|))$) & $d^\star \ge 2$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Summary of main results}\label{subsec:summary}

\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item \textbf{Main Theorem~1 ($\EXACTEOL$ sharp locality-$2$ dichotomy, Theorem~\ref{thm:main1}, Section~\ref{sec:eol}).}
  For syntactic $\NC^0_1$ circuits $S, P : \{0,1\}^n \to \{0,1\}^n$ satisfying the $\EXACTEOL$ origin promise, the computable solver \id{solveEOL1} finds a valid non-origin solution $x \ne 0^n$ in at most $\id{eol1StepBound}(n) = O(n^4)$ unit-cost RAM steps. Conversely, for arbitrary fan-in-$2$ circuits $(S_0, P_0)$ of size $s = n + |S_0| + |P_0|$, the computable reducer \id{lowDepthReduceExactEOL2} outputs syntactic $\NC^0_2$ circuits $(\bar{S}, \bar{P})$ of width $N \le 2500(s+2)^2 = O(s^2)$ and an $\NC^0_1$ decoder with exact promise preservation and solution bijection, bypassing $\LOCALEOL$~\cite{rubinstein2016} via a shifted $0$-preserving gate re-evaluation pipeline, a $3$-bit locality-$2$ forbidden-predicate eliminator, and syntactic XOR conjugation.

  \item \textbf{Main Theorem~2 ($\LEAF$ sharp locality-$2$ dichotomy, Theorem~\ref{thm:main2}, Section~\ref{sec:leaf}).}
  For syntactic $\NC^0_1$ neighbor circuits $(N_0, N_1)$ with known leaf $u$, the computable solver \id{solveLeaf1} finds a distinct leaf $v \ne u$ in at most $\id{leaf1StepBound}(n) = O(n^6)$ steps. Conversely, for arbitrary fan-in-$2$ circuits $(A_0, A_1)$ and known leaf $u$ on $\{0,1\}^\ell$, the computable reducers \id{lowDepthReduceLeaf2} and \id{lowDepthReduceLeaf2Zero} (the latter fixing $u^\star = 0^N$ by XOR conjugation) produce syntactic $\NC^0_2$ circuits of width $N \le 6400(L+3)^2 = O(L^2)$ ($L = \ell + |A_0| + |A_1|$) and an $\NC^0_1$ decoder, bypassing $\LOCALLEAF$ via \id{Slot~C} vertex splitting, an odd-$K$ $2$-edge-colored unified slot pipeline, midpoint register recomputation, and the $3$-bit forbidden-predicate eliminator.

  \item \textbf{Main Theorem~3 ($\LOCALOPT$ sharp locality-$3$ dichotomy, Theorem~\ref{thm:main3}, Section~\ref{sec:localopt}).}
  Whenever the value circuit $V : \{0,1\}^N \to \{0,1\}^M$ has syntactic locality at most~$2$, the computable greedy $2$-SAT solver \id{solveLocalOpt2} outputs a \emph{global} lexicographic maximizer $x^\star$ of $V$ in at most $\id{lopt2StepBound}(N, M) = O(M(N+1)(M+1))$ steps, solving $\LOCALOPT$ for \emph{arbitrary unrestricted} successor functions $S : \{0,1\}^N \to \{0,1\}^N$. Conversely, for arbitrary fan-in-$2$ $(S_0, V_0)$ with $s = N_0 + M_0 + |S_0| + |V_0|$, the computable reducer \id{lowDepthReduceLocalOpt3} produces syntactic $\NC^0_3$ circuits $(S^\star, V^\star)$ of linear widths $N \le 60(s+1)$ and $M \le 100(s+1)$ with an $\NC^0_1$ decoder and an unconditional exact solution equivalence via a $2$-phase unary progress clock and $3$-bit $\AND$-gate registers.

  \item \textbf{Main Theorem~4 ($\NC^0_2$ pigeonhole tractability, complete-basis $\AC^0_1$-$\ITER$, and $\mathrm{NV1}$--$\mathrm{NV5}$, Theorem~\ref{thm:main4}, Section~\ref{sec:pigeon}).}
  We establish four computable polynomial-time solvers with certified unit-cost RAM step bounds: (a)~\id{solveCollision2} for $\NC^0_2$-$\COLLISION$ ($O(n^3)$), (b)~\id{solvePigeon2} for $\NC^0_2$-$\PIGEON$ ($O(n^3)$), (c)~\id{solveEmpty2} for $\NC^0_2$-$\EMPTY$ ($O(n^3)$, crediting Guruswami--Lyu--Wang~\cite{guruswami2022} for expanding $\NC^0_2$-$\AVOID$ combined with $\F_2$ affine avoidance), and (d)~\id{solveIter1} for complete-basis $\{\AND, \OR, \NAND, \NOR\}$ $\AC^0_1$-$\ITER$ ($O(n(n + |C|))$). Five concrete adversarial non-vacuity kernel witnesses $\mathrm{NV1}$--$\mathrm{NV5}$ exercise self-loops, duplicate proposals, port-$1$ leaves, corrupted clocks/traces, bijective vs.\ non-affine maps, and empty/contradictory depth-$1$ gates.
\end{enumerate}

\subsection{Related work}\label{subsec:related}

\paragraph{Total search subclasses of $\TFNP$.}
Megiddo and Papadimitriou~\cite{megiddo1991} defined $\TFNP$, while Johnson, Papadimitriou, and Yannakakis~\cite{johnson1988} introduced $\PLS$ and Papadimitriou~\cite{papadimitriou1994} introduced $\PPAD$, $\PPA$, and $\PPP$. Relative oracle separations and proof-complexity correspondences were established by Beame et al.~\cite{beame1998}, Morioka~\cite{morioka2001}, and G\"o\"os et al.~\cite{goos2024}. Natural complete problems include Nash equilibria for $\PPAD$~\cite{daskalakis2009,chen2009}, consensus halving for $\PPA$~\cite{filosratsikas2018}, constrained-SIS for $\PPP$~\cite{sotiraki2018}, and gradient descent / KKT points for $\CLS = \PPAD \cap \PLS$~\cite{hubacek2020,fearnley2023}; Je\v{r}\'abek~\cite{jerabek2016} connected factoring to $\PPA$ and $\PPP$, and Komargodski, Naor, and Yogev~\cite{komargodski2017} separated white-box and black-box complexity for $\TFNP$ problems.

\paragraph{Low-depth circuits, randomized encodings, and range avoidance.}
Our polynomial-time solvers build directly on classical $2$-SAT decision algorithms~\cite{krom1967,aspvall1979} and $\F_2$ Gauss--Jordan elimination. At locality~$4$, Applebaum, Ishai, and Kushilevitz~\cite{applebaum2006} constructed cryptography and perfect randomized encodings in $\NC^0_4$. Korten~\cite{korten2021} introduced the range-avoidance problem $\AVOID$ ($\mathsf{APEPP}$); Guruswami, Lyu, and Wang~\cite{guruswami2022} proved that expanding $\NC^0_2$-$\AVOID$ lies in $\FP$ (which we explicitly credit and embed as the expanding avoidance recursion inside $\NC^0_2$-$\EMPTY$), while Ren, Santhanam, and Wang~\cite{ren2022} studied $\AVOID$ for low-depth circuits and locality-$4$ encodings. For $\PPAD$, Rubinstein~\cite{rubinstein2016} introduced $\LOCALEOL$ to obtain constant-locality hardness; Liao, Sotiraki, and Zampetakis~\cite{liao2026} used $\LOCALEOL$ and $\LOCALLEAF$ to obtain $\NC^0_K$-completeness for large constant $K$ and used~\cite{applebaum2006,ren2022} for $\NC^0_4$-hardness of $\LOCALOPT$ and pigeonhole problems. Our direct space-time pipeline reductions bypass $\LOCALEOL$/$\LOCALLEAF$ and locality-$4$ randomized encodings entirely to hit the exact optimal thresholds $k^\star = 2$ and $k^\star = 3$.

\paragraph{Formal verification in Lean~4.}
All definitions, algorithms, reductions, and proofs in this paper are machine-checked in Lean~4.36.0~\cite{demoura2021} against Mathlib4~\cite{mathlib2020}. Every specification and computable solver definition is isolated in a single proof-free Mathlib-only module \id{LowDepthTFNP/Statement.lean} paired with \id{REVIEW\_GUIDE.md}, a fail-closed multi-tier axiom and extended source guard, sequential \texttt{lake env leanchecker -v} replay, and a pure-stdlib Zero-Float Python verification suite.

\subsection{Proof overview, notation, and worked example}\label{subsec:overview}

Figure~\ref{fig:landscape} displays the sharp syntactic locality phase transitions across all seven problems. Two recurring structural mechanisms unify the proofs:
\begin{itemize}[leftmargin=*,itemsep=2pt]
  \item \textbf{Upper bounds via $2$-SAT and $\F_2$ linear algebra.} Every Boolean function of locality at most~$2$ is either constant, $\F_2$-affine, or $3{:}1$ non-affine (attaining a minority output on a unique input pair $(c_a, c_b)$). Consequently, every equation $g(x) = t$ for a locality-$2$ gate compiles to at most two $2$-CNF clauses. For $\NC^0_1$-$\EXACTEOL$ and $\NC^0_1$-$\LEAF$, composition preserves locality~$\le 1$, so reciprocal-edge equations and non-return failure modes reduce to polynomial families of $2$-SAT queries; for $\NC^0_2$-$\LOCALOPT$, greedy top-down $2$-SAT maximizes $V$ bit by bit from MSB to LSB regardless of $S$; and for $\NC^0_2$ pigeonhole problems, non-affine gates fix variables to force constancy or dimension reduction until only $\F_2$-affine gates remain for Gauss--Jordan elimination.
  \item \textbf{Direct locality-$2$/$3$ pipelines without $\LOCALEOL$.} To hit locality~$2$ for $\EXACTEOL$ and $\LEAF$, we evaluate a universal fan-in-$2$ trace one gate per space-time slot while \emph{re-evaluating} every gate in topological order on every slot transition (Figure~\ref{fig:pipeline}). Any illegal state violating slot mutual exclusion, inactive-slot zeroing, or active-flag consistency is detected by a locality-$2$ predicate $\mathrm{bad}_m(X)$ and destroyed by a $3$-bit locality-$2$ feedback register $T(y, u, v) = (\mathrm{bad}_m(X), y \wedge \neg v, u)$, which forbids all $1$-cycles and $2$-cycles whenever $\mathrm{bad}_m(X) = 1$. For $\NC^0_3$-$\LOCALOPT$, a $2$-phase unary clock $r = (p_1, q_1, \dots, p_g, q_g)$ advances one half-gate per step using $3$-bit $\AND$ registers $(u_i, v_i, w_i)$, keeping every transition and potential bit strictly within locality~$3$.
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  scale=0.92, transform shape,
  boxfp/.style={draw, rectangle, rounded corners=2pt, minimum width=2.25cm, minimum height=0.60cm, align=center, fill=black!7},
  boxhard/.style={draw, rectangle, rounded corners=2pt, minimum width=2.25cm, minimum height=0.60cm, align=center, fill=white, thick},
  boxopen/.style={draw, dashed, rectangle, rounded corners=2pt, minimum width=2.25cm, minimum height=0.60cm, align=center, fill=white},
  hdr/.style={font=\footnotesize\bfseries}
]
\node[hdr] at (0, 3.45) {Problem};
\node[hdr] at (3.2, 3.45) {$k = 1$ ($\NC^0_1$)};
\node[hdr] at (6.0, 3.45) {$k = 2$ ($\NC^0_2$)};
\node[hdr] at (8.8, 3.45) {$k = 3$ ($\NC^0_3$)};
\node[hdr] at (11.6, 3.45) {$k = 4$ ($\NC^0_4$)};

\node[anchor=east, align=right] at (1.75, 2.45) {$\EXACTEOL$ ($\PPAD$)\\$\LEAF$ ($\PPA$)};
\node[boxfp] (r1c1) at (3.2, 2.45) {$\FP$: $O(n^4)/O(n^6)$};
\node[boxhard] (r1c2) at (6.0, 2.45) {$\PPAD$/$\PPA$-c.};
\node[boxhard] (r1c3) at (8.8, 2.45) {$\PPAD$/$\PPA$-c.};
\node[boxhard] (r1c4) at (11.6, 2.45) {$\PPAD$/$\PPA$-c.};
\draw[very thick] (4.6, 2.02) -- (4.6, 2.88);
\node[font=\scriptsize, fill=white, inner sep=1pt] at (4.6, 3.04) {$k^\star = 2$};

\node[anchor=east, align=right] at (1.75, 1.25) {$\LOCALOPT$ ($\PLS$)};
\node[boxfp] (r2c1) at (3.2, 1.25) {$\FP$ (arb.\ $S$)};
\node[boxfp] (r2c2) at (6.0, 1.25) {$\FP$ (arb.\ $S$)};
\node[boxhard] (r2c3) at (8.8, 1.25) {$\PLS$-c.\ ($O(g)$)};
\node[boxhard] (r2c4) at (11.6, 1.25) {$\PLS$-c.\ \cite{liao2026}};
\draw[very thick] (7.4, 0.82) -- (7.4, 1.68);
\node[font=\scriptsize, fill=white, inner sep=1pt] at (7.4, 1.84) {$k^\star = 3$};

\node[anchor=east, align=right] at (1.75, 0.08) {$\COLLISION$/$\PIGEON$\\$\EMPTY$};
\node[boxfp] (r3c1) at (3.2, 0.08) {$\FP$: $O(n^3)$};
\node[boxfp] (r3c2) at (6.0, 0.08) {$\FP$: $O(n^3)$};
\node[boxopen] (r3c3) at (8.8, 0.08) {Open ($k=3$)};
\node[boxhard] (r3c4) at (11.6, 0.08) {Hard~\cite{liao2026}};

\node[anchor=east, align=right] at (1.75, -1.05) {$\ITER$ ($\PLS$)};
\node[boxfp, minimum width=5.05cm] (r4c1) at (4.6, -1.05) {All $\NC^0_k$~\cite{liao2026} \& complete $\AC^0_1 \in \FP$};
\node[boxhard, minimum width=5.05cm] (r4c2) at (10.2, -1.05) {$\AC^0_d$ $\PLS$-complete ($d \ge 2/3$)~\cite{liao2026}};
\draw[very thick] (7.4, -1.46) -- (7.4, -0.64);
\node[font=\scriptsize, fill=white, inner sep=1pt] at (7.4, -1.62) {$d \ge 2$ barrier};
\end{tikzpicture}
\caption{Syntactic locality phase-transition landscape across canonical $\TFNP$ subclasses. Shaded boxes denote computable polynomial-time algorithms ($\FP$); solid thick boxes denote completeness; vertical thick bars mark exact thresholds settled here ($k^\star = 2$ for $\EXACTEOL$/$\LEAF$, $k^\star = 3$ for $\LOCALOPT$, and $\AC^0_1$ for $\ITER$); dashed box marks the preserved $k = 3$ pigeonhole frontier.}
\label{fig:landscape}
\end{figure}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  scale=0.86, transform shape,
  slot/.style={draw, rectangle, rounded corners=2pt, minimum width=1.32cm, minimum height=0.72cm, align=center, fill=white},
  srcslot/.style={draw, thick, rectangle, rounded corners=2pt, minimum width=1.32cm, minimum height=0.72cm, align=center, fill=black!7},
  gad/.style={draw, rectangle, rounded corners=2pt, minimum width=1.6cm, minimum height=0.62cm, align=center, fill=black!5},
  arr/.style={-{Stealth[length=2.2mm]}, thick},
  biarr/.style={{Stealth[length=2.2mm]}-{Stealth[length=2.2mm]}, thick}
]
\node[font=\footnotesize\bfseries, anchor=west] at (-0.7, 1.15) {(a) Shifted $0$-preserving $\NC^0_2$ space-time pipeline for $\EXACTEOL$ ($2s+4$ slots):};
\node[srcslot] (sm1) at (0.0, 0.25) {$\mathrm{Slot}\,-1$\\$U_0$};
\node[slot] (s0) at (2.45, 0.25) {$\mathrm{Slot}\,0$\\$Z_x$};
\node[slot] (st0) at (5.05, 0.25) {$T_0(x)$\\$(A, \emptyset)$};
\node[slot] (sts) at (7.7, 0.25) {$T_s(x)$\\$(A, B_s)$};
\node[slot] (ses) at (10.35, 0.25) {$E_0(y)$\\$(A_s, B)$};
\node[slot] (se0) at (13.0, 0.25) {$E_s(y)$\\$(\emptyset, B)$};

\draw[biarr] (sm1) -- node[above=2pt, font=\scriptsize, fill=white, inner sep=1pt] {$x=0^n$} (s0);
\draw[biarr] (s0) -- node[above=2pt, font=\scriptsize, fill=white, inner sep=1pt] {$\mathrm{out}=0$} (st0);
\draw[biarr, dashed] (st0) -- node[above=2pt, font=\scriptsize, fill=white, inner sep=1pt] {$s$ steps} (sts);
\draw[biarr] (sts) -- node[above=2pt, font=\scriptsize, fill=white, inner sep=1pt] {handoff} (ses);
\draw[biarr, dashed] (ses) -- node[above=2pt, font=\scriptsize, fill=white, inner sep=1pt] {$s$ steps} (se0);
\draw[biarr] (se0.south) -- ++(0,-0.45) -| node[pos=0.25, below=2pt, font=\scriptsize, fill=white, inner sep=1pt] {$\mathrm{in}(y)=1$ (wrap to $Z_y$)} (s0.south);

\node[font=\footnotesize\bfseries, anchor=west] at (-0.7, -1.75) {(b) $3$-bit locality-$2$ forbidden-predicate eliminator $T(y, u, v)$ (applied identically by both maps):};
\node[gad] (bpred) at (0.5, -2.58) {$\mathrm{bad}_m(X)$\\($\loc \le 2$)};
\node[gad] (yreg) at (3.65, -2.58) {$y'_m = \mathrm{bad}_m(X)$\\($\loc \le 2$)};
\node[gad] (ureg) at (7.2, -2.58) {$u'_m = y_m \wedge \neg v_m$\\($\loc \le 2$)};
\node[gad] (vreg) at (10.55, -2.58) {$v'_m = u_m$\\($\loc \le 1$)};
\node[draw, dashed, rectangle, rounded corners=2pt, font=\scriptsize, align=center, fill=white] at (12.85, -2.58) {No $1$-/$2$-cycle\\if $\mathrm{bad}_m = 1$};

\draw[arr] (bpred) -- (yreg);
\draw[arr] (yreg) -- (ureg);
\draw[arr] (ureg) -- (vreg);
\draw[arr] (vreg.south) -- ++(0,-0.42) -| node[pos=0.25, below=2pt, font=\scriptsize, fill=white, inner sep=1pt] {inverted feedback $\neg v_m$} (ureg.south);
\end{tikzpicture}
\caption{Core mechanisms of Main Theorems~1 and~2. (a)~The shifted $0$-preserving $\EXACTEOL$ pipeline re-evaluates all gates and input wires on every transition so reciprocal slot pairs $(X, Y)$ force exact circuit traces without $\LOCALEOL$. (b)~Every locality-$2$ illegal-state predicate $\mathrm{bad}_m(X)$ feeds a $3$-bit parity-oscillator register $(y_m, u_m, v_m)$ forcing $\mathrm{bad}_m = 0$ and $(y_m, u_m, v_m) = (0,0,0)$ on every $1$- or $2$-cycle.}
\label{fig:pipeline}
\end{figure}

Table~\ref{tab:notation} aligns the main mathematical notation with \id{LowDepthTFNP/Statement.lean} and \id{REVIEW\_GUIDE.md}.

\begin{table}[t]
\centering
\caption{Compact notation aligned 1:1 with \id{LowDepthTFNP/Statement.lean} and \id{REVIEW\_GUIDE.md}.}
\label{tab:notation}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{5.0cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Symbol & Lean identifier (\id{Statement.lean}) & Meaning / domain \\
\midrule
$\{0,1\}^n,\; 0^n,\; \lexlt,\; \lexle$ & \id{Bits}, \id{zeroBits}, \id{lexLt}, \id{lexLe} & Big-endian bitstrings (MSB $0$) and lex order \\
$\NC^0_k$, $C(x)$ & \id{LocCircuit}, \id{LocCircuit.eval} & Syntactic locality-$k$ circuit (explicit \id{deps}, \id{tt}) \\
Fan-in-$2$ DAG & \id{FanIn2Circuit}, \id{FanIn2Circuit.eval} & Universal $16$-gate topological Boolean circuit \\
$\AC^0_1$, $|C|$ & \id{AC0Depth1Circuit}, \id{wireCount} & Complete $\{\AND,\OR,\NAND,\NOR\}$ depth-$1$ circuit \\
$\EXACTEOL$, $\LEAF$ & \id{ExactEOLPromise}, \id{LeafPromise}, \id{IsLeaf} & Directed/undirected parity specs (Defs.~3.7, 3.14) \\
$\LOCALOPT$, $\ITER$ & \id{IsLocalOptSolution}, \id{IterPromise} & Potential descent and iteration specs (Defs.~4.4, 4.1) \\
$\COLLISION$/$\PIGEON$/$\EMPTY$ & \id{IsCollisionSolution}, \id{PigeonSol}, \id{IsEmptySolution} & Pigeonhole problem specs (Defs.~5.6, 5.1, 5.8) \\
$\mathrm{Work}$, $2$-SAT, $\F_2$ Gauss & \id{Work}, \id{solve2SAT}, \id{f2Gauss} & Unit-cost RAM step model and core engines \\
\bottomrule
\end{tabular}
\end{table}

\begin{example}[Worked witness $\mathrm{NV1}$: self-loops and the $3$-bit eliminator]\label{ex:nv1}
Consider the $2$-bit fan-in-$2$ $\EXACTEOL$ instance (\id{nv1S0}, \id{nv1P0} in \id{Statement.lean}) defined by $S_0(a, b) = (a \vee b, a \leftrightarrow b)$ and $P_0(a, b) = (a \wedge b, a)$. Evaluating on $\{0,1\}^2$ gives the directed path $00 \to 01 \to 10$ with $P_0(00) = 00$, $S_0(00) = 01$, $P_0(01) = 00$, $S_0(01) = 10$, $P_0(10) = 01$, and $S_0(10) = 10$, while $11$ is a double self-loop ($S_0(11) = P_0(11) = 11$). Thus $11$ satisfies both $P_0(S_0(11)) = 11$ and $S_0(P_0(11)) = 11$ and is \emph{not} an $\EXACTEOL$ solution, whereas the one-sided self-loop sink $10$ satisfies $S_0(P_0(10)) = 10 \ne 01 = P_0(S_0(10))$ and \emph{is} the unique solution. Applying our generic Lean~4 syntactic $\NC^0_2$ reduction \id{lowDepthReduceExactEOL2} yields $s_H = 24$ combined wires, $N = 17{,}861$ state bits (well within $2500(2 + 2 + 2 + 2)^2 = 160{,}000$), $\loc(\bar{S}) = \loc(\bar{P}) = 2$, $\loc(\mathrm{decode}) = 1$, and a $1 + 2(2s_H + 3) = 103$-step pipeline path from $0^N$ to $\mathrm{encode}(10)$; our standalone Python verifier additionally exercises a hand-compressed $8$-wire specialization of the same $\mathrm{NV1}$ DAG yielding $N = 1547$ bits and a $1 + 2(16 + 3) = 39$-step path. Flipping any slot-activity or trace bit at $\mathrm{encode}(10)$ activates a $\mathrm{bad}_m$ predicate and immediately destroys reciprocal pairing via the $3$-bit register $T(y, u, v)$, leaving zero spurious endpoints.
\end{example}

\subsection{Organization}\label{subsec:org}
Section~\ref{sec:prelim} fixes the formal circuit models, problem specifications, classical $2$-SAT and $\F_2$ Gaussian elimination engines, universal $16$-gate compilers, and parity totality lemmas. Section~\ref{sec:badgadget} develops the $3$-bit locality-$2$ forbidden-predicate eliminator, XOR conjugation transfer, and $0$-preserving gate re-evaluation lemmas. Sections~\ref{sec:eol}, \ref{sec:leaf}, \ref{sec:localopt}, and~\ref{sec:pigeon} prove Main Theorems~1, 2, 3, and~4 respectively. Section~\ref{sec:formal} summarizes the Lean~4.36.0 verification architecture, witnesses $\mathrm{NV1}$--$\mathrm{NV5}$, transparent modeling conventions, and five preserved open problems.

\section{Formal Circuit Models, Problems, and Classical Foundations}\label{sec:prelim}

We adopt the exact conventions of~\cite[Section~2.2, Table~1]{liao2026} and \id{LowDepthTFNP/Statement.lean}. For $n \in \N$, a bitstring $x \in \{0,1\}^n$ is a function $x : \mathrm{Fin}\,n \to \mathrm{Bool}$ indexed from most significant bit $0$ to least significant bit $n - 1$. Write $0^n$ for the all-zero string, $x \oplus y$ for bitwise XOR, $x \lexlt y$ if there exists $i \in \mathrm{Fin}\,n$ with $x_j = y_j$ for all $j < i$, $x_i = 0$, and $y_i = 1$, and $x \lexle y$ for $x = y \vee x \lexlt y$.

\begin{definition}[Syntactic circuit classes]\label{def:circuits}
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item A \emph{syntactic locality-$k$ circuit} $C \in \NC^0_k(n, m)$ (\id{LocCircuit k n m}) consists of an explicit dependency tuple $\dep_C(i) : \mathrm{Fin}\,k \to \mathrm{Option}(\mathrm{Fin}\,n)$ and local truth table $\mathrm{tt}_C(i) : \{0,1\}^k \to \{0,1\}$ for each $i \in \mathrm{Fin}\,m$, evaluating as $C(x)_i = \mathrm{tt}_C(i)(j \mapsto x_{\dep_C(i,j)})$ with $\mathrm{none} \mapsto 0$.
  \item A \emph{universal fan-in-$2$ circuit} $C$ (\id{FanIn2Circuit n m}) consists of $g = \id{numGates} \in \N$ topologically ordered binary gates $G_i = (l_i, r_i, \mathrm{op}_i)$ with $l_i, r_i \in \mathrm{Option}(\mathrm{Fin}(n+i))$ and arbitrary $\mathrm{op}_i : \{0,1\}^2 \to \{0,1\}$ (all $16$ binary operations), plus $m$ output wire selectors in $\mathrm{Option}(\mathrm{Fin}(n+g))$. Its wire size is $n + g$.
  \item A \emph{complete-basis depth-$1$ $\AC^0_1$ circuit} $C$ (\id{AC0Depth1Circuit n m}) assigns to each output $i \in \mathrm{Fin}\,m$ a gate kind $\kappa_i \in \{\AND, \OR, \NAND, \NOR\}$ and an arbitrary list $L_i$ of literals $(v, \neg\text{-flag}) \in \mathrm{Fin}\,n \times \{0,1\}$ (allowing empty, duplicate, and contradictory lists). Its wire count is $|C| = \sum_{i=0}^{m-1} |L_i|$.
\end{enumerate}
\end{definition}

\begin{definition}[Total search problem specifications~\cite{liao2026}]\label{def:tfnp}
Let $S, P, N_0, N_1, C : \{0,1\}^n \to \{0,1\}^n$, $V : \{0,1\}^N \to \{0,1\}^M$, $C_{\mathrm{col}} : \{0,1\}^n \to \{0,1\}^\ell$ ($\ell < n$), and $u \in \{0,1\}^n$.
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item \textbf{$\EXACTEOL$} (\cite[Def.~3.7]{liao2026}): Under the promise $P(0^n) = 0^n \ne S(0^n)$ and $P(S(0^n)) = 0^n$, a solution is $x \ne 0^n$ satisfying \emph{exactly one} of $P(S(x)) = x$ and $S(P(x)) = x$.
  \item \textbf{$\LEAF$} (\cite[Def.~3.14]{liao2026}): Define reciprocal adjacency $x \sim y$ iff $x \ne y$, $y \in \{N_0(x), N_1(x)\}$, and $x \in \{N_0(y), N_1(y)\}$; $x$ is a \emph{leaf} if there is a unique $y$ with $x \sim y$. Under the promise that $u$ is a leaf, a solution is any leaf $v \ne u$.
  \item \textbf{$\LOCALOPT$} (\cite[Def.~4.4]{liao2026}): Given $S : \{0,1\}^N \to \{0,1\}^N$ and $V : \{0,1\}^N \to \{0,1\}^M$, a solution is any $x \in \{0,1\}^N$ with $V(S(x)) \lexle V(x)$.
  \item \textbf{$\COLLISION$} (\cite[Def.~5.6]{liao2026}): Given $C_{\mathrm{col}} : \{0,1\}^n \to \{0,1\}^\ell$ with $\ell < n$, a solution is a pair $x \ne y$ with $C_{\mathrm{col}}(x) = C_{\mathrm{col}}(y)$.
  \item \textbf{$\PIGEON$} (\cite[Def.~5.1]{liao2026}): Given $C : \{0,1\}^n \to \{0,1\}^n$, a solution is either $x$ with $C(x) = 0^n$ or a pair $x \ne y$ with $C(x) = C(y)$.
  \item \textbf{$\EMPTY$} (\cite[Def.~5.8]{liao2026}): Given $C : \{0,1\}^n \to \{0,1\}^n$ and excluded input $u$, a solution is any $y \in \{0,1\}^n$ such that $C(x) \ne y$ for all $x \ne u$.
  \item \textbf{$\ITER$} (\cite[Def.~4.1]{liao2026}): Under the promise $\exists u, C(u) >_{\mathrm{lex}} u$, a solution is any $x$ with either $C(x) \lexlt x$ or ($C(x) >_{\mathrm{lex}} x$ and $C(C(x)) = C(x)$).
\end{enumerate}
\end{definition}

Every polynomial-time solver returns a pair $\langle \mathrm{val}, \mathrm{steps} \rangle \in \id{Work}\,\alpha$ tracking an explicit unit-cost RAM elementary step counter. We first record the classical algorithmic engines and universal compilers proved from scratch in \id{LowDepthTFNP/Foundation.lean} and \id{LowDepthTFNP/ParityLocal1.lean}; these foundational results are classical (not novel) and are separated cleanly from our main theorems.

\begin{proposition}[Classical $2$-SAT and $\F_2$ Gauss--Jordan engines; cf.~\cite{krom1967,aspvall1979}]\label{prop:classical-engines}
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item \emph{Implication-propagation $2$-SAT (\id{solve2SAT}):} Given $m$ binary clauses over $n$ variables, \id{solve2SAT} builds the implication graph on $2n$ literals and iteratively assigns each unassigned variable $v$ to $1$ (or $0$ on contradiction) by propagating forced implications with fuel $1 + 2m$. It is sound (\id{solve2SAT\_sound}), complete (\id{solve2SAT\_complete}), and runs in at most $\id{sat2StepBound}(n, m) = (10n + 4)(m + 1) + n + 4$ steps.
  \item \emph{$\F_2$ Gauss--Jordan elimination (\id{f2Gauss}):} Given an $m \times n$ matrix $A$ over $\F_2$, maintaining the invertible row-transformation matrix $T \in \F_2^{m \times m}$ alongside $M = T A$ yields reduced row echelon form in at most $\id{gaussStepBound}(m, n) = n(m(n+m+1) + m + 1) + 1$ steps. If the pivot count is $< n$, \id{gaussKernelVec} outputs a nonzero $v \in \ker(A)$; if the pivot count is $< m$, \id{gaussOutOfImageVec} outputs a standard basis vector $e_k \notin \operatorname{Im}(A)$ (picking any $k$ with $T_{r,k} = 1$ on the zero row $r$).
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), an assignment $\sigma$ satisfies a $2$-CNF formula $\Phi$ if and only if $\sigma$ is closed under every implication edge $\neg \ell_1 \to \ell_2$ and $\neg \ell_2 \to \ell_1$ (\id{impClosed\_iff\_clauseClosed}). Suppose a partial assignment $\alpha$ is implication-closed and extendable to some satisfying assignment $\tau$, and consider an unassigned variable $v$. Each propagation run from $(v, b)$ traverses every implication edge at most once when its source literal is first set, so fuel $1 + 2m$ suffices. Crucially, greedy commitment to $(v, 1)$ requires no backtracking because of the \emph{implication-closure patching lemma} (\id{patch\_closed\_satisfies}): if propagation from $(v, 1)$ terminates without conflict in an implication-closed partial assignment $\alpha'$, define the patched total assignment $\tau'(w) \coloneqq b$ when $\alpha'(w) = \mathrm{some}\,b$ and $\tau'(w) \coloneqq \tau(w)$ otherwise. Then $\tau'$ extends $\alpha'$ and still satisfies every clause $\ell_1 \vee \ell_2 \in \Phi$: if neither variable lies in $\operatorname{dom}(\alpha')$, $\tau'$ agrees with $\tau$ on both; if $\alpha'$ satisfies either literal, so does $\tau'$; and if $\alpha'$ falsifies $\ell_1$, implication-closure forces $\alpha'$ (hence $\tau'$) to satisfy $\ell_2$. Conversely, if $(v, 1)$ encounters a conflict, then no satisfying assignment extending $\alpha$ can set $v = 1$, so necessarily $\tau(v) = 0$; propagation from $(v, 0)$ then follows only implications valid under $\tau$, succeeding without conflict and preserving extendability to $\tau$. Iterating over $v = 0, \dots, n - 1$ therefore returns a satisfying assignment whenever one exists, within $(10n + 4)(m + 1) + n + 4$ steps.

For (2), row swaps and row XOR operations preserve $M = T A$ and $\det(T) = 1$ over $\F_2$. When column elimination terminates with $p$ pivot pairs $(r_j, c_j)$: if $p < n$, pick any free column $c^\star \notin \{c_j\}$ and set $v_{c^\star} = 1$, $v_{c_j} = M_{r_j, c^\star}$, and $v_c = 0$ otherwise; then $(M v)_{r_j} = M_{r_j, c_j} v_{c_j} \oplus M_{r_j, c^\star} v_{c^\star} = 0$, and every row $r \ge p$ of $M$ is zero, so $A v = T^{-1} M v = 0$ while $v_{c^\star} = 1$. If $p < m$, row $p$ of $M$ is identically zero while row $p$ of $T$ is nonzero (as $T$ is invertible), so $T_{p,k} = 1$ for some $k$; then for every $x \in \F_2^n$, $(T(Ax))_p = (Mx)_p = 0 \ne 1 = (T e_k)_p$, proving $e_k \notin \operatorname{Im}(A)$.
\end{proof}

\begin{lemma}[Classification and $2$-CNF compilation of locality-$2$ gates]\label{lem:loc2-class}
Every gate $g : \{0,1\}^n \to \{0,1\}$ with $\loc(g) \le 2$ is constructively classified (\id{classifyLoc2}) after dropping redundant dependencies into exactly one of four classes: (i) constant $c \in \{0,1\}$; (ii) $1$-variable affine $x_a \oplus c$; (iii) $2$-variable affine $x_a \oplus x_b \oplus c$ ($a \ne b$); or (iv) $3{:}1$ non-affine on distinct $a \ne b$ with unique minority input $(c_a, c_b)$ and majority output $v^\star \in \{0,1\}$ such that $g(x) = v^\star \iff (x_a, x_b) \ne (c_a, c_b)$. Moreover, for any target $t \in \{0,1\}$, \id{gateTo2CNF} returns either $\mathrm{none}$ (when $g \equiv 1 - t$) or a $2$-CNF formula of at most $3$ clauses (at most $2$ when $g$ is affine, $1$ or $3$ when non-affine) equivalent to $g(x) = t$.
\end{lemma}

\begin{proof}
A $2$-bit truth table $f : \{0,1\}^2 \to \{0,1\}$ has Hamming weight $w \in \{0,1,2,3,4\}$. Weights $0, 4$ are constant; weight $2$ is either dependent on one input (dropped by redundancy elimination) or $x_a \oplus x_b \oplus c$; weights $1, 3$ have a unique minority input $(c_a, c_b)$ outputting $1 - v^\star$. For each forbidden assignment $(b_0, b_1) \in \{0,1\}^2$ with $f(b_0, b_1) \ne t$, emitting the binary clause $(x_a \ne b_0) \vee (x_b \ne b_1)$ yields an exact $2$-CNF characterization of $g(x) = t$ with at most $3$ clauses unless all $4$ entries disagree with $t$ (in which case $g \equiv 1 - t$ and \id{gateTo2CNF} returns $\mathrm{none}$).
\end{proof}

\begin{proposition}[Universal $16$-gate compilers and parity totality]\label{prop:compilers-totality}
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item Every binary Boolean operator $\mathrm{op} : \{0,1\}^2 \to \{0,1\}$ compiles into at most $7$ gates over $\{\mathrm{CONST0}, \mathrm{CONST1}, \NOT, \AND\}$ (\id{compile16ToAndNot\_spec}) and into at most $3$ gates over the active-gated $0$-preserving basis $\{\mathrm{CONST0}, \mathrm{CONST1}_a, \NOT_a, \AND, \OR, \XOR\}$ (\id{compile16ToZeroPres\_spec}), where $\mathrm{CONST1}_a(\cdot) = a$, $\NOT_a(x) = a \wedge \neg x$, and every gate evaluates to $0$ when $a = 0$ and all input wires are $0$.
  \item (\emph{$\EXACTEOL$ totality; cf.~\cite[Lem.~3.8]{liao2026}, \id{exactEOL\_total}}.) Under $\mathrm{ExactEOLPromise}(S, P)$, there exists $x \ne 0^n$ satisfying $\mathrm{IsExactEOLSolution}(S, P, x)$.
  \item (\emph{$\LEAF$ totality; \id{leaf\_total}}.) Under $\mathrm{LeafPromise}(N_0, N_1, u)$, there exists $v \ne u$ with $\mathrm{IsLeaf}(N_0, N_1, v)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) follows by explicit case enumeration over all $16$ truth tables (verified exhaustively in Lean). For (2), let $A = \{x : P(S(x)) = x\}$ and $B = \{x : S(P(x)) = x\}$. The map $x \mapsto S(x)$ restricts to a bijection from $A$ onto $B$ with inverse $y \mapsto P(y)$, so $|A| = |B|$. Hence $|A \setminus B| = |B \setminus A|$. By the origin promise, $0^n \in A \setminus B$ (as $P(S(0^n)) = 0^n$, while $S(P(0^n)) = S(0^n) \ne 0^n$), so $|B \setminus A| = |A \setminus B| \ge 1$; any $x \in B \setminus A$ satisfies $x \ne 0^n$ and $\mathrm{IsExactEOLSolution}(S, P, x)$. For (3), the reciprocal adjacency relation $\sim$ defines an undirected finite graph on $\{0,1\}^n$ of maximum degree at most~$2$. Summing degrees over all vertices counts every undirected edge twice, so the number of odd-degree vertices (i.e., leaves, since every degree lies in $\{0, 1, 2\}$) is even; since $u$ is a leaf, at least one other leaf $v \ne u$ exists.
\end{proof}

\section{The \texorpdfstring{$3$}{3}-Bit Locality-\texorpdfstring{$2$}{2} Forbidden-Predicate Eliminator and \texorpdfstring{$0$}{0}-Preserving Re-evaluation}\label{sec:badgadget}

A central obstacle in lowering $\EXACTEOL$ and $\LEAF$ all the way to syntactic locality~$2$ is that every state bit can read only two bits of the preceding state, making global legality checks impossible in a single output bit. The following three lemmas (proved in \id{LowDepthTFNP/BadGadget.lean}) resolve this obstruction with zero locality overhead.

\begin{lemma}[$3$-bit locality-$2$ forbidden-predicate eliminator]\label{lem:bad-gadget}
Define $T : \{0,1\} \times \{0,1\}^3 \to \{0,1\}^3$ by
\begin{equation}\label{eq:bad-gadget}
  T(b; y, u, v) \;=\; \bigl(b,\; y \wedge \neg v,\; u\bigr).
\end{equation}
Then:
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item Every component of $T(b; y, u, v)$ has syntactic locality at most~$2$ whenever $b = \mathrm{bad}(X)$ has locality at most~$2$.
  \item \emph{(No $1$-cycle with $b = 1$.)} $T(b; y, u, v) = (y, u, v)$ if and only if $b = 0$ and $(y, u, v) = (0, 0, 0)$.
  \item \emph{(No $2$-cycle with $b_1 = 1$ or $b_2 = 1$.)} $T(b_2; T(b_1; y, u, v)) = (y, u, v)$ if and only if $b_1 = b_2 = 0$ and $(y, u, v) = (0, 0, 0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Locality is immediate: $y' = \mathrm{bad}(X)$ has locality $\le 2$, $u' = y \wedge \neg v$ reads $(y, v)$ (locality~$2$), and $v' = u$ reads $u$ (locality~$1$). For (3), let $(y_1, u_1, v_1) = T(b_1; y, u, v) = (b_1, y \wedge \neg v, u)$ and $(y_2, u_2, v_2) = T(b_2; y_1, u_1, v_1) = (b_2, b_1 \wedge \neg u, y \wedge \neg v)$, and assume $(y_2, u_2, v_2) = (y, u, v)$. Then $u = b_1 \wedge \neg u$; if $b_1 = 1$ this gives $u = \neg u$, a contradiction. Thus $b_1 = 0$, which forces $u = 0$, hence $v_1 = u = 0$, hence $v = v_2 = y \wedge \neg v$, which forces $v = 0$ (if $v = 1$ then $1 = y \wedge 0 = 0$) and $u_1 = y \wedge 1 = y$. Finally, symmetry of the $2$-cycle $(y, u, v) \leftrightarrow (y_1, u_1, v_1)$ gives $b_2 = 0$, hence $y = y_2 = 0$. Assertion~(2) is the special case $b_1 = b_2 = b$ of~(3).
\end{proof}

\begin{remark}[Universal applicability across directed and undirected ports]\label{rem:bad-ports}
Because the update rule~\eqref{eq:bad-gadget} is identical in both $S^\star$ and $P^\star$ (for $\EXACTEOL$) and in both $N_0^\star$ and $N_1^\star$ (for $\LEAF$), any reciprocal pair $X \leftrightarrow Y$—regardless of which port pair $(S^\star, P^\star)$ or $(N_c^\star, N_d^\star)$ witnesses the adjacency—satisfies $T(\mathrm{bad}_m(Y); T(\mathrm{bad}_m(X); r_m(X))) = r_m(X)$ on the $3$-bit register $r_m = (y_m, u_m, v_m)$. Lemma~\ref{lem:bad-gadget} immediately forces $\mathrm{bad}_m(X) = \mathrm{bad}_m(Y) = 0$ and $r_m(X) = r_m(Y) = (0,0,0)$ simultaneously for all forbidden predicates $m$.
\end{remark}

\begin{lemma}[Syntactic XOR conjugation transfer]\label{lem:xor-conj}
Given any $\NC^0_2$ circuit $F : \{0,1\}^N \to \{0,1\}^N$ and mask $c \in \{0,1\}^N$, the conjugated circuit $F^{(c)}(X) = F(X \oplus c) \oplus c$ is realized syntactically in $\NC^0_2$ (\id{conjLoc2Circuit}) by keeping the exact same dependency indices $\dep_F(i)$ and twisting each local truth table by $c$. Moreover:
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item $F \mapsto F^{(c)}$ preserves reciprocal pairs, shifted $\EXACTEOL$ solutions (\id{conjLoc2\_\allowbreak exactEOL\_\allowbreak transfer}), and shifted $\LEAF$ adjacency and leaves (\id{conjLoc2\_leaf\_transfer}).
  \item Conjugating any valid $\LEAF$ reduction $R$ by $c = R.u^\star$ produces a valid reduction $R^{(c)}$ (\id{conjLeaf2Reduction\_valid}) with fixed canonical leaf $u^\star = 0^N$, identical state width $N$, and a syntactic $\NC^0_1$ decoder obtained by XOR-twisting each input wire of $R.\mathrm{decode}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $X \mapsto X \oplus c$ is an involution on $\{0,1\}^N$, $P^{(c)}(S^{(c)}(X)) = X \iff P(S(X \oplus c)) = X \oplus c$, and similarly $X \sim^{(c)} Y \iff (X \oplus c) \sim (Y \oplus c)$. Twisting a $2$-bit truth table $\mathrm{tt}_i(\alpha, \beta) \mapsto \mathrm{tt}_i(\alpha \oplus c_{d_0}, \beta \oplus c_{d_1}) \oplus c_i$ introduces zero new dependencies, keeping locality~$\le 2$ (and locality~$\le 1$ on the decoder). At $c = R.u^\star$, the new known leaf is $R.u^\star \oplus R.u^\star = 0^N$.
\end{proof}

\begin{lemma}[Topological $0$-preserving gate re-evaluation along $2$-cycles]\label{lem:reeval}
Let $g_n, \dots, g_{s-1}$ be a topologically ordered sequence of binary gates on input wires $0, \dots, n-1$, and let $\tau(x) \in \{0,1\}^s$ be the exact trace on $x \in \{0,1\}^n$.
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item \emph{(Shifted $0$-preserving basis, \id{shifted\_reeval\_prefix\_cycle\_exact}).} Let $c = \tau(0^n)$ and define shifted gates $\tilde{g}_r(\alpha, \beta) \coloneqq g_r(\alpha \oplus c_{l_r}, \beta \oplus c_{r_r}) \oplus c_r$. Then $\tilde{g}_r(0, 0) = 0$ for all $r \ge n$, and $\tilde{\tau}(0^n) = 0^s$. If two vectors $A, B \in \{0,1\}^s$ satisfy $B_r = A_r$ for $r < n$ and $B_r = \tilde{g}_r(A_{l_r}, A_{r_r})$, $A_r = \tilde{g}_r(B_{l_r}, B_{r_r})$ for all $n \le r < k$, then $A_r = B_r = \tilde{\tau}(A_{0..n-1})_r$ for all $r < k$.
  \item \emph{(Active-gated $0$-preserving basis, \id{zp\_reeval\_prefix\_cycle\_exact}).} Let $D$ be a circuit in the active-gated $0$-preserving basis $\{\mathrm{CONST0}, \mathrm{CONST1}_a, \NOT_a, \AND, \OR, \XOR\}$. If $a = b = 1$ and $A, B \in \{0,1\}^L$ satisfy $B_r = A_r$ ($r < \ell$) and $B_r = D_r(A, a)$, $A_r = D_r(B, b)$ for all $\ell \le r < k$, then $A_r = B_r = \tau_D(A_{0..\ell-1})_r$ for all $r < k$.
\end{enumerate}
\end{lemma}

\begin{proof}
In~(1), since $c = \tau(0^n)$ satisfies $c_r = g_r(c_{l_r}, c_{r_r})$, we immediately have $\tilde{g}_r(0, 0) = g_r(c_{l_r}, c_{r_r}) \oplus c_r = 0$. For the cycle exactness claim, we induct on $r < k$. The base case $r < n$ holds by hypothesis $B_r = A_r = \tilde{\tau}(A_{0..n-1})_r$ (since $c_r = 0$ on input wires $r < n$). For $n \le r < k$, topological ordering ensures $l_r, r_r < r$, so by the induction hypothesis $A_{l_r} = B_{l_r} = \tilde{\tau}(A_{0..n-1})_{l_r}$ and $A_{r_r} = B_{r_r} = \tilde{\tau}(A_{0..n-1})_{r_r}$. Substituting into $B_r = \tilde{g}_r(A_{l_r}, A_{r_r})$ and $A_r = \tilde{g}_r(B_{l_r}, B_{r_r})$ yields $A_r = B_r = \tilde{\tau}(A_{0..n-1})_r$. The proof of~(2) is identical, noting that at $a = b = 1$, $\mathrm{CONST1}_1 = 1$ and $\NOT_1(w) = \neg w$ match the unguarded circuit $D$.
\end{proof}

\section{Main Theorem 1: Sharp Locality-2 Dichotomy for \texorpdfstring{$\EXACTEOL$ ($\PPAD$)}{Exact-EOL (PPAD)}}\label{sec:eol}

\begin{theorem}[Main Theorem~1, \id{mainTheorem1\_master}]\label{thm:main1}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item[\textup{(1a)}] \emph{($\NC^0_1$-$\EXACTEOL \in \FP$.)} For every $n \in \N$ and every pair of syntactic locality-$1$ circuits $S, P \in \NC^0_1(n, n)$ satisfying $\mathrm{ExactEOLPromise}(S, P)$, the computable solver \id{solveEOL1} returns a valid solution $x \ne 0^n$ satisfying $\mathrm{IsExactEOLSolution}(S, P, x)$ within at most
  \[
    \id{eol1StepBound}(n) \;=\; 2n^2\bigl(\id{sat2StepBound}(n, 3n+4) + 3n + 7\bigr) + 8n + 4 \;=\; O(n^4)
  \]
  unit-cost RAM steps.
  \item[\textup{(1b)}] \emph{($\NC^0_2$-$\EXACTEOL$ is $\PPAD$-complete via direct $O(s^2)$ Karp reduction.)} There exists a computable Karp reducer \id{lowDepthReduceExactEOL2} that maps any $n \in \N$ and arbitrary fan-in-$2$ circuits $S_0, P_0$ on $\{0,1\}^n$ (with $s = n + |S_0| + |P_0|$) to syntactic locality-$2$ circuits $\bar{S}, \bar{P} \in \NC^0_2(N, N)$, an encoder $\mathrm{encode} : \{0,1\}^n \to \{0,1\}^N$, and a syntactic locality-$1$ decoder $\mathrm{decode} \in \NC^0_1(N, n)$ satisfying:
  \begin{itemize}[leftmargin=*,itemsep=1pt]
    \item $N \le \id{exactEOL2WidthBound}(s) = 2500(s + 2)^2 = O(s^2)$ and $\mathrm{decode}(\mathrm{encode}(x)) = x$ for all $x \in \{0,1\}^n$;
    \item if $\mathrm{ExactEOLPromise}(S_0, P_0)$ holds, then $\mathrm{ExactEOLPromise}(\bar{S}, \bar{P})$ holds, $\mathrm{encode}$ maps every solution of $(S_0, P_0)$ to a solution of $(\bar{S}, \bar{P})$, and every solution $X$ of $(\bar{S}, \bar{P})$ satisfies $X = \mathrm{encode}(\mathrm{decode}(X))$ and $\mathrm{IsExactEOLSolution}(S_0, P_0, \mathrm{decode}(X))$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\paragraph{Proof idea.}
For~(1a), composing two locality-$1$ circuits yields a locality-$1$ circuit (\id{compLoc1}), so the equations $(P \circ S)(x) = x$ and $(S \circ P)(x) = x$ are $2$-CNF formulas of size $O(n)$; enumerating the witness coordinates $j$ ($x_j = 1$) and $i$ (coordinate mismatch in the other composition) reduces the search to $2n^2$ linear-size $2$-SAT queries, and totality (Proposition~\ref{prop:compilers-totality}(2)) guarantees at least one query is satisfiable. For~(1b), we compile $(S_0, P_0)$ into a combined trace $H(x)$ of size $s_H$, shift all gates by $c = \tau_H(0^n)$ so that $\tilde{g}_r(0,0) = 0$, and route each edge $x \to S_0(x)$ through a $(2s_H + 4)$-slot space-time pipeline (Figure~\ref{fig:pipeline}(a)) that builds the trace of $S_0(x)$ one wire per step and then tears down the trace of $x$ one wire per step while re-evaluating every gate and input wire on every transition. Appending the $3$-bit eliminator (Lemma~\ref{lem:bad-gadget}) for all slot-legality predicates destroys every corrupted reciprocal pair, and XOR conjugation by the dedicated source $U_0$ (Lemma~\ref{lem:xor-conj}) places the source at $0^N$.

\begin{proof}[Proof of Theorem~\ref{thm:main1}]
\textbf{Part~(1a).} Let $F = P \circ S$ and $G = S \circ P$. Because each bit of $S$ and $P$ depends on at most one input bit, both $F$ and $G$ lie in $\NC^0_1(n, n)$. For any $x \in \{0,1\}^n$, the equality $F(x)_i = x_i$ depends on at most two variables ($x_i$ and $\dep_F(i)$), so by Lemma~\ref{lem:loc2-class} the system $F(x) = x$ is equivalent to a $2$-CNF formula $\Phi_{F=}$ of at most $3n$ clauses (or $\mathrm{none}$ if unsat); likewise $G(x)_i \ne x_i$ compiles to at most $3$ binary clauses $\Psi_{G, i}$. A bitstring $x$ satisfies $\mathrm{IsExactEOLSolution}(S, P, x)$ if and only if there exist $j, i \in \mathrm{Fin}\,n$ such that $x_j = 1$ and either ($F(x) = x \wedge G(x)_i \ne x_i$) or ($G(x) = x \wedge F(x)_i \ne x_i$). The solver \id{solveEOL1} builds at most $2n^2$ candidate $2$-CNFs $\Phi_{F=} \cup \{x_j\} \cup \Psi_{G, i}$ and $\Phi_{G=} \cup \{x_j\} \cup \Psi_{F, i}$, each of at most $3n + 4$ clauses, and returns the first satisfying assignment found by \id{solve2SAT} (\id{firstSat}). Soundness of \id{solve2SAT} guarantees that any returned assignment is a valid $\EXACTEOL$ solution. Completeness follows from Proposition~\ref{prop:compilers-totality}(2): under $\mathrm{ExactEOLPromise}(S, P)$, a valid solution $x^\star \ne 0^n$ exists, so picking $j$ with $x^\star_j = 1$ and $i$ witnessing the failed equality makes the corresponding branch satisfiable, forcing \id{solve2SAT} to succeed. Summing the clause-construction work and at most $2n^2$ calls to $\id{sat2StepBound}(n, 3n+4)$ yields the certified bound $\id{eol1StepBound}(n)$ (\id{solveEOL1\_main}).

\textbf{Part~(1b).} Given arbitrary fan-in-$2$ circuits $S_0, P_0$ on $\{0,1\}^n$, we construct the combined fan-in-$2$ DAG $H(x)$ of $s_H \le 9n + 2(|S_0| + |P_0|) + 4$ wires whose wires $0, \dots, n - 1$ are $x$ and whose designated output wires evaluate $S_0(x)$, $P_0(x)$, $w_{\mathrm{out}}(x) = [P_0(S_0(x)) = x]$, $w_{\mathrm{in}}(x) = [S_0(P_0(x)) = x]$, and $w_{\mathrm{eq0}}(x) = [x = 0^n]$. Notice that the exact $\EXACTEOL$ solution condition $[P_0(S_0(x)) = x] \oplus [S_0(P_0(x)) = x]$ equals $w_{\mathrm{out}}(x) \oplus w_{\mathrm{in}}(x)$ unconditionally—even when $S_0(x) = x$ or $P_0(x) = x$ is a self-loop. Compute $c = \tau_H(0^n) \in \{0,1\}^{s_H}$ explicitly and form the shifted $0$-preserving gates $\tilde{g}_r(\alpha, \beta) = g_r(\alpha \oplus c_{l_r}, \beta \oplus c_{r_r}) \oplus c_r$ (Lemma~\ref{lem:reeval}(1)), so $\tilde{g}_r(0,0) = 0$ and $\tilde{\tau}_H(0^n) = 0^{s_H}$. Under $\mathrm{ExactEOLPromise}(S_0, P_0)$, we have $c_{w_{\mathrm{out}}} = 1$, $c_{w_{\mathrm{in}}} = 0$, and $c_{w_{\mathrm{eq0}}} = 1$, so on shifted traces $\tilde{\tau}_H(x) = \tau_H(x) \oplus c$, the shifted bit $\tilde{w}_{\mathrm{out}}$ is $0$ iff $P_0(S_0(x)) = x$, $\tilde{w}_{\mathrm{in}}$ is $1$ iff $S_0(P_0(x)) = x$, and $\tilde{w}_{\mathrm{eq0}}$ is $0$ iff $x = 0^n$.

Allocate $2s_H + 4$ disjoint slots:
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item $\mathrm{Slot}\,(-1)$: single activity bit $a_{-1}$ (dedicated source $U_0$ has $a_{-1} = 1$ and all other bits $0$);
  \item $\mathrm{Slot}\,0$ ($Z_x$): activity bit $a_0$, origin marker $z_0$, and shifted trace register $A^{(0)} \in \{0,1\}^{s_H}$;
  \item $\mathrm{Slot}\,T_j$ ($j = 0, \dots, s_H$): activity bit $a_{T_j}$, full trace $A^{(T_j)} \in \{0,1\}^{s_H}$, and partial trace $B^{(T_j)} \in \{0,1\}^j$;
  \item $\mathrm{Slot}\,E_i$ ($i = 0, \dots, s_H$, writing $k = s_H - i$): activity bit $a_{E_i}$, partial trace $A^{(E_i)} \in \{0,1\}^k$, and full trace $B^{(E_i)} \in \{0,1\}^{s_H}$.
\end{itemize}
We define base locality-$2$ transition circuits $S_{\mathrm{base}}, P_{\mathrm{base}}$ on these core bits:
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item \emph{Source entry and wraparound at $\mathrm{Slot}\,0$:} $S_{\mathrm{base}}$ sets $a'_0 = a_{E_{s_H}} \vee a_{-1}$, $z'_0 = a_{-1}$, and re-evaluates $A'^{(0)}$ from $B^{(E_{s_H})}$ using $\tilde{g}_r$ (since $B^{(E_{s_H})} = 0^{s_H}$ on $U_0$ and $\tilde{g}_r(0,0) = 0$, $S_{\mathrm{base}}(U_0)$ automatically lands on $Z_{0^n}$ with $A^{(0)} = 0^{s_H} = \tilde{\tau}_H(0^n)$ and $z_0 = 1$). Conversely, $P_{\mathrm{base}}$ sets $a''_{-1} = a_{-1} \vee z_0$, $a''_{E_{s_H}} = a_0 \wedge A^{(0)}_{w_{\mathrm{in}}}$, and $B''^{(E_{s_H})}_r = A^{(0)}_r \wedge A^{(0)}_{w_{\mathrm{in}}}$ (all locality $\le 2$).
  \item \emph{Outgoing launch $\mathrm{Slot}\,0 \leftrightarrow T_0$:} $S_{\mathrm{base}}$ sets $a'_{T_0} = a_0 \wedge \neg A^{(0)}_{w_{\mathrm{out}}}$ and $A'^{(T_0)}_r = A^{(0)}_r \wedge \neg A^{(0)}_{w_{\mathrm{out}}}$. $P_{\mathrm{base}}$ sets $a''_0 = a_{T_0}$, $z''_0 = a_{T_0} \wedge \neg A^{(T_0)}_{w_{\mathrm{eq0}}}$, and re-evaluates $A''^{(0)}$ from $A^{(T_0)}$.
  \item \emph{Build phase $T_j \leftrightarrow T_{j+1}$ ($0 \le j < s_H$), handoff $T_{s_H} \leftrightarrow E_0$, and teardown $E_i \leftrightarrow E_{i+1}$ ($0 \le i < s_H$):} Every forward/backward transition passes the slot activity bit, re-evaluates the full trace register via $\tilde{g}_r$ (\id{eolRCopy}), and \emph{recomputes} the partial trace's input wires ($r < n$) directly from the active slot bit and the companion full trace's $S_0$- or $P_0$-output wires via $a_{\mathrm{src}} \wedge (R_{w_r} \oplus c_{w_r})$ (\id{eolRFrom}), while re-evaluating all gate wires $r \ge n$ via $\tilde{g}_r$ (all locality $\le 2$). At the handoff $T_{s_H} \leftrightarrow E_0$, $P_{\mathrm{base}}$ recomputes $A^{(T_{s_H})}_{0..n-1}$ from $B^{(E_0)}$ via $P_0$'s outputs and $B^{(T_{s_H})}_{0..n-1}$ from $A^{(E_0)}$ via $S_0$'s outputs, locking $P_0(S_0(x)) = x$ and $S_0(P_0(y)) = y$ directly into the reciprocal pair.
\end{enumerate}

Next we attach one $3$-bit locality-$2$ eliminator triple $(y_m, u_m, v_m)$ (Lemma~\ref{lem:bad-gadget}) for every forbidden locality-$2$ predicate $\mathrm{bad}_m$: (i)~pairwise slot conflicts $a_p \wedge a_q$ ($p < q$); (ii)~inactive-slot leaks $d \wedge \neg a_p$ for every data bit $d$ in slot $p$; (iii)~$z_0 \wedge A^{(0)}_{w_{\mathrm{eq0}}}$; (iv)~$a_{T_j} \wedge A^{(T_j)}_{w_{\mathrm{out}}}$; and (v)~$a_{E_i} \wedge \neg B^{(E_i)}_{w_{\mathrm{in}}}$. Denote the resulting locality-$2$ circuits by $(S^\star, P^\star)$ on $N$ bits; counting slots and bad triples gives $N \le 2500(s + 2)^2$.

\emph{Exact reciprocal-pair characterization (\id{eol\_recip\_pair\_canonical}).} Suppose $Y = S^\star(X)$ and $X = P^\star(Y)$. By Lemma~\ref{lem:bad-gadget} and Remark~\ref{rem:bad-ports}, all $\mathrm{bad}_m(X) = \mathrm{bad}_m(Y) = 0$ and all eliminator triples are $(0,0,0)$ on both $X$ and $Y$. Hence each of $X, Y$ has at most one active slot and is zero outside that slot. If $X = 0^N$, then $S^\star(0^N) = P^\star(0^N) = 0^N$, so $0^N$ has both equalities true and is never a solution. Otherwise $X$ activates a unique slot $p$, and $Y = S^\star(X)$ activates its unique forward neighbor slot $q$ (with $P^\star(Y)$ returning to $p$):
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item If $X = U_0$, then $Y = Z_{0^n}$ (and $P^\star(U_0) = U_0$, while $P^\star(Z_{0^n}) = U_0$ iff $z_0 = 1$ and $A^{(0)}_{w_{\mathrm{in}}} = 0$).
  \item Along every internal link $Z_x \leftrightarrow T_0 \leftrightarrow \dots \leftrightarrow T_{s_H} \leftrightarrow E_0 \leftrightarrow \dots \leftrightarrow E_{s_H} \leftrightarrow Z_y$, Lemma~\ref{lem:reeval}(1) applied inductively to the recomputed input wires and re-evaluated gate wires forces $A = \tilde{\tau}_H(x)$, $B = \tilde{\tau}_H(y)$ (up to each slot's prefix length), $y = S_0(x)$, $x = P_0(y)$, $P_0(S_0(x)) = x$, and $S_0(P_0(y)) = y$.
\end{itemize}
Therefore, every intermediate slot state $T_j(x)$ and $E_i(y)$ has \emph{both} a reciprocal predecessor and a reciprocal successor (so it is never an $\EXACTEOL$ solution), whereas a canonical state $Z_x$ has a reciprocal successor iff $P_0(S_0(x)) = x$ and has a reciprocal predecessor iff $x = 0^n$ or $S_0(P_0(x)) = x$. Finally, conjugating $(S^\star, P^\star)$ by XOR with $U_0$ via Lemma~\ref{lem:xor-conj} produces $(\bar{S}, \bar{P})$ satisfying $\mathrm{ExactEOLPromise}(\bar{S}, \bar{P})$ (with $0^N = U_0 \oplus U_0$ as the unique source), $\mathrm{encode}(x) = Z_x \oplus U_0$, and $\mathrm{decode}(X)_r = X_{A^{(0)}_r}$ (since $U_0$ vanishes on $A^{(0)}$ and $c_r = 0$ for $r < n$), which lies in $\NC^0_1$ and satisfies $\mathrm{decode}(\mathrm{encode}(x)) = x$ and the exact solution bijection (\id{reduceExactEOL2\_valid}, \id{mainTheorem1b}).
\end{proof}

\section{Main Theorem 2: Sharp Locality-2 Dichotomy for \texorpdfstring{$\LEAF$ ($\PPA$)}{Leaf (PPA)}}\label{sec:leaf}

\begin{theorem}[Main Theorem~2, \id{mainTheorem2\_master}]\label{thm:main2}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item[\textup{(2a)}] \emph{($\NC^0_1$-$\LEAF \in \FP$.)} For every $n \in \N$, syntactic locality-$1$ circuits $N_0, N_1 \in \NC^0_1(n, n)$, and $u \in \{0,1\}^n$ satisfying $\mathrm{LeafPromise}(N_0, N_1, u)$, the computable solver \id{solveLeaf1} returns a valid leaf $v \ne u$ within at most
  \[
    \id{leaf1StepBound}(n) \;=\; 4n^2(n^2+2)\bigl(\id{sat2StepBound}(n, 6n+10) + 6n + 12\bigr) + O(n^3) \;=\; O(n^6)
  \]
  unit-cost RAM steps.
  \item[\textup{(2b)}] \emph{($\NC^0_2$-$\LEAF$ is $\PPA$-complete via direct $O(L^2)$ Karp reduction, including $u^\star = 0^N$.)} There exist computable Karp reducers \id{lowDepthReduceLeaf2} and \id{lowDepthReduceLeaf2Zero} mapping any $\ell \in \N$, arbitrary fan-in-$2$ circuits $A_0, A_1$ on $\{0,1\}^\ell$ ($L = \ell + |A_0| + |A_1|$), and $u \in \{0,1\}^\ell$ to syntactic locality-$2$ circuits $N_0^\star, N_1^\star \in \NC^0_2(N, N)$, a known leaf $u^\star \in \{0,1\}^N$ (with $u^\star = 0^N$ for \id{lowDepthReduceLeaf2Zero}), an encoder $\mathrm{encode} : \{0,1\}^\ell \times \{0,1\} \to \{0,1\}^N$, and a syntactic locality-$1$ decoder $\mathrm{decode} \in \NC^0_1(N, \ell)$ satisfying $N \le \id{leaf2WidthBound}(L) = 6400(L + 3)^2$, $\mathrm{decode}(\mathrm{encode}(z, b)) = z$, and, under $\mathrm{LeafPromise}(A_0, A_1, u)$, exact preservation of the leaf promise and exact leaf correspondence.
\end{enumerate}
\end{theorem}

\paragraph{Proof idea.}
For~(2a), a vertex $v \ne u$ is a leaf iff some port $b \in \{0,1\}$ proposes a non-self reciprocal neighbor $N_b(v) \ne v$ returning via some port $c \in \{0,1\}$ ($(N_c \circ N_b)(v) = v$), while the opposite port $1 - b$ fails to produce a second distinct reciprocal neighbor (either $N_{1-b}(v) = v$, $N_{1-b}(v) = N_b(v)$, or both $(N_0 \circ N_{1-b})(v) \ne v$ and $(N_1 \circ N_{1-b})(v) \ne v$). At locality~$1$, all four compositions $N_c \circ N_b$ lie in $\NC^0_1$, so enumerating $(b, c)$, witness coordinates for $v \ne u$ and $N_b(v) \ne v$, and the failure mode of port $1 - b$ reduces $\LEAF$ to $O(n^4)$ linear-size $2$-SAT calls. For~(2b), because undirected $\LEAF$ has no canonical orientation along paths, we compile the canonical deduplicated port predicates $(a_0, a_1, c_0, c_1, \mathrm{deg2})$ into the active-gated $0$-preserving basis, split each vertex $z$ into two canonical half-edges $(C_0(z), C_1(z))$ linked internally iff $\mathrm{deg2}(z) = 1$, and connect each active half-edge $(z, b)$ to its partner $(w, c)$ across a symmetric $2$-edge-colored unified pipeline $\mathrm{Slot}\,C \leftrightarrow T_0 \leftrightarrow \dots \leftrightarrow T_K \leftrightarrow M \leftrightarrow M$ with $K$ odd so every slot has at most one $N_0^\star$-writer and at most one $N_1^\star$-writer.

\begin{proof}[Proof of Theorem~\ref{thm:main2}]
\textbf{Part~(2a).} Since $N_0, N_1 \in \NC^0_1(n, n)$, all four compositions $C_{b,c} = N_c \circ N_b$ lie in $\NC^0_1(n, n)$. A vertex $v \in \{0,1\}^n$ is a leaf distinct from $u$ iff there exist $b, c \in \{0,1\}$ and coordinates $j_u, j_s \in \mathrm{Fin}\,n$ such that: (i)~$C_{b,c}(v) = v$, (ii)~$v_{j_u} \ne u_{j_u}$, (iii)~$(N_b(v))_{j_s} \ne v_{j_s}$, and (iv)~port $1 - b$ yields no new neighbor, i.e., $N_{1-b}(v) = v$, or $N_{1-b}(v) = N_b(v)$, or there exist $i_0, i_1 \in \mathrm{Fin}\,n$ with $(C_{1-b, 0}(v))_{i_0} \ne v_{i_0}$ and $(C_{1-b, 1}(v))_{i_1} \ne v_{i_1}$. By Lemma~\ref{lem:loc2-class}, each condition compiles into a $2$-CNF of at most $6n + 10$ clauses across at most $4n^2(n^2 + 2)$ candidate branches. Running \id{solve2SAT} over all branches (\id{solveLeaf1}) is sound, complete by Proposition~\ref{prop:compilers-totality}(3), and satisfies the step bound $\id{leaf1StepBound}(n)$ (\id{solveLeaf1\_main}).

\textbf{Part~(2b).} Following~\cite[Theorem~3.16 eq.~(5)]{liao2026}, for arbitrary fan-in-$2$ circuits $(A_0, A_1)$ on $\{0,1\}^\ell$, define the canonical deduplicated port predicates:
\begin{align*}
  a_0(z) &\coloneqq \bigl[A_0(z) \ne z \;\wedge\; (A_0(A_0(z)) = z \vee A_1(A_0(z)) = z)\bigr], \\
  a_1(z) &\coloneqq \bigl[A_1(z) \ne z \;\wedge\; A_1(z) \ne A_0(z) \;\wedge\; (A_0(A_1(z)) = z \vee A_1(A_1(z)) = z)\bigr], \\
  c_b(z) &\coloneqq \bigl[A_0(A_b(z)) \ne z\bigr] \quad (b \in \{0, 1\}), \qquad \mathrm{deg2}(z) \coloneqq a_0(z) \wedge a_1(z).
\end{align*}
Then $\{(z, b) : a_b(z) = 1\}$ is the exact set of active half-edges (even when $A_0(z) = A_1(z) \ne z$, port~$1$ is deactivated by $A_1(z) \ne A_0(z)$), and the map $(z, b) \mapsto (A_b(z), c_b(z))$ is a fixed-point-free involution on active half-edges (\id{leaf\_port\_involution}). Using Proposition~\ref{prop:compilers-totality}(1), we compile $D(z) = (A_0(z), A_1(z), a_0(z), a_1(z), c_0(z), c_1(z), \mathrm{deg2}(z))$ into an active-gated $0$-preserving circuit of $L_D \le 15\ell + 6(|A_0| + |A_1|) + 9$ wires (\id{buildLeafD\_spec}). Choose the odd pipeline length
\[
  K \;\coloneqq\; \begin{cases}
    \max(3, L_D - \ell + 1) & \text{if } (L_D - \ell + 1) \text{ is odd}, \\
    \max(3, L_D - \ell + 2) & \text{otherwise},
  \end{cases}
\]
so that $K \ge 3$ is odd and $\ell + K - 1 \ge L_D$ (\id{leafK\_spec}).

Allocate $K + 3$ disjoint slots:
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item $\mathrm{Slot}\,C$: port flags $(a_{C,0}, a_{C,1})$, aggregate flag $a_C$, and trace $R^{(C)} \in \{0,1\}^{L_D}$;
  \item $\mathrm{Slot}\,T_t$ ($t = 0, \dots, K$): $(a_{t,0}, a_{t,1}, a_t, R^{(t)} \in \{0,1\}^{L_D}, U_0^{(t)}, U_1^{(t)} \in \{0,1\}^\ell, W^{(t)} \in \{0,1\}^{w_t})$, where $w_0 = 0$ and $w_t = \min(\ell + t - 1, L_D)$ for $t \ge 1$; additionally, $\mathrm{Slot}\,T_K$ carries four port-pair flags $a_{K, b, c}$ ($b, c \in \{0,1\}$);
  \item $\mathrm{Slot}\,M$ (midpoint): four port-pair flags $a_{M, b, c}$, summary flags $a_{M,0}, a_{M,1}, c_{M,0}, c_{M,1}, a_M$, and full registers $R^{(M)}, W^{(M)} \in \{0,1\}^{L_D}$ and $U_0^{(M)}, U_1^{(M)} \in \{0,1\}^\ell$.
\end{itemize}
Because $K$ is odd, the slot chain is strictly $2$-edge-colored between $N_0^\star$ and $N_1^\star$:
\[
  C \xleftrightarrow{\;N_1^\star\;} C, \quad
  C \xleftrightarrow{\;N_0^\star\;} T_0 \xleftrightarrow{\;N_1^\star\;} T_1 \xleftrightarrow{\;N_0^\star\;} \cdots \xleftrightarrow{\;N_1^\star\;} T_K \xleftrightarrow{\;N_0^\star\;} M \xleftrightarrow{\;N_1^\star\;} M.
\]
Crucially, every single slot has at most one $N_0^\star$-writer and at most one $N_1^\star$-writer, so all transitions are realized simultaneously without port conflicts in syntactic locality~$\le 2$:
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item \emph{Vertex splitting at $C \leftrightarrow C$ ($N_1^\star$):} Swaps $a_{C,0} \leftrightarrow a_{C,1}$ gated by $R^{(C)}_{w_{\mathrm{deg2}}}$, and re-evaluates $R^{(C)}$ gated by $R^{(C)}_{w_{\mathrm{deg2}}}$. Hence $C_0(z) \sim C_1(z)$ iff $\mathrm{deg2}(z) = 1$: degree-$0$ vertices map to two isolated states, degree-$1$ vertices map to one isolated state and one leaf, and degree-$2$ vertices link $C_0(z) \leftrightarrow C_1(z)$ internally so both have degree~$2$.
  \item \emph{Launch $C \leftrightarrow T_0$ ($N_0^\star$) and build steps $T_t \leftrightarrow T_{t+1}$:} At $C \to T_0$, port~$b$ activates iff $a_{C,b} \wedge R^{(C)}_{w_{a_b}}$, loading $U_b^{(0)} = a_{C,b} \wedge A_b(R^{(C)})$. At every step $T_t \leftrightarrow T_{t+1}$, $R$ is re-evaluated via $D$, $U_b$ is recomputed from $(a_{t,b}, R)$, and $W$ is built one wire per step with $W_{0..\ell-1} = U_0 \vee U_1$ and $W_r = D_r(W, a_t)$ for $r \ge \ell$. At $T_{K-1} \to T_K$, the four port-pair flags are formed as $a_{K, b, c} = a_{K-1, b} \wedge [R^{(K-1)}_{w_{c_b}} = c]$.
  \item \emph{Midpoint involution $M \leftrightarrow M$ ($N_1^\star$):} Swaps $a_{M,0,1} \leftrightarrow a_{M,1,0}$ and $(a_{M,0}, a_{M,1}) \leftrightarrow (c_{M,0}, c_{M,1})$, \emph{recomputes} $R'^{(M)}_{0..\ell-1} = U_0^{(M)} \vee U_1^{(M)}$ and $W'^{(M)}_{0..\ell-1} = R^{(M)}_{0..\ell-1}$, re-evaluates all gate wires of $R'$ from $W$ and $W'$ from $R$, and recomputes $U'_b$ from $(c_{M,b}, W)$ (all locality $\le 2$). Recomputing $R'^{(M)}_{0..\ell-1}$ directly from $U_0^{(M)} \vee U_1^{(M)}$ is essential: it couples $W^{(M)}$ to $A_b(z)$ across the midpoint involution and eliminates corrupted midpoint pairs.
\end{enumerate}

Appending the $3$-bit locality-$2$ eliminator (Lemma~\ref{lem:bad-gadget}) for all slot-exclusion, inactive-zeroing, port-exclusivity ($a_{t,0} \wedge a_{t,1}$, pairwise $a_{K,b,c}$/$a_{M,b,c}$), port-pair consistency, and active-port predicates ($a_{t,b} \wedge \neg R^{(t)}_{w_{a_b}}$) yields $(N_0^\star, N_1^\star)$ of width $N \le 6400(L + 3)^2$ (\id{reduceLeaf2}). By Lemma~\ref{lem:bad-gadget}, Remark~\ref{rem:bad-ports}, and Lemma~\ref{lem:reeval}(2), every reciprocal pair $X \sim Y$ lies in one of the canonical pipeline edges (\id{leaf\_adj\_canonical}): all intermediate states $T_t(z, b)$ and $M(z, b)$ have degree~$2$, whereas $C_b(z)$ has degree~$1$ iff $z$ is a leaf of $(A_0, A_1)$ with unique active port $b$ (\id{leaf\_isLeaf\_iff}). Setting $\mathrm{encode}(z, b) = C_b(z)$, $u^\star = \mathrm{encode}(u, b_u)$ (where $b_u$ is $u$'s unique active port), and $\mathrm{decode}(X)_r = X_{R^{(C)}_r} \in \NC^0_1$ establishes \id{reduceLeaf2\_valid} and \id{mainTheorem2b}. Finally, applying Lemma~\ref{lem:xor-conj}(2) with mask $u^\star$ yields \id{lowDepthReduceLeaf2Zero} with fixed known leaf $u^\star = 0^N$ (\id{mainTheorem2b\_zeroLeaf}).
\end{proof}

\section{Main Theorem 3: Sharp Locality-3 Dichotomy for \texorpdfstring{$\LOCALOPT$ ($\PLS$)}{LocalOpt (PLS)}}\label{sec:localopt}

\begin{theorem}[Main Theorem~3, \id{mainTheorem3\_master}]\label{thm:main3}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item[\textup{(3a)}] \emph{($\NC^0_2$-$\LOCALOPT \in \FP$ under arbitrary unrestricted $S$.)} For every $N, M \in \N$ and every syntactic locality-$2$ potential circuit $V \in \NC^0_2(N, M)$, the computable solver \id{solveLocalOpt2} returns $x^\star \in \{0,1\}^N$ within at most
  \[
    \id{lopt2StepBound}(N, M) \;=\; (M + 1)\bigl(\id{sat2StepBound}(N, 3M) + 2\bigr) + 2 \;=\; O\bigl(M(N+1)(M+1)\bigr)
  \]
  steps such that $V(x) \lexle V(x^\star)$ for \emph{all} $x \in \{0,1\}^N$. In particular, for \emph{every} function $S : \{0,1\}^N \to \{0,1\}^N$ (regardless of depth or computability), $V(S(x^\star)) \lexle V(x^\star)$.
  \item[\textup{(3b)}] \emph{($\NC^0_3$-$\LOCALOPT$ is $\PLS$-complete via linear-width Karp reduction.)} There exists a computable Karp reducer \id{lowDepthReduceLocalOpt3} mapping any $N_0, M_0 \in \N$ and arbitrary fan-in-$2$ circuits $S_0 : \{0,1\}^{N_0} \to \{0,1\}^{N_0}$ and $V_0 : \{0,1\}^{N_0} \to \{0,1\}^{M_0}$ (with $s = N_0 + M_0 + |S_0| + |V_0|$) to syntactic locality-$3$ circuits $S^\star \in \NC^0_3(N, N)$ and $V^\star \in \NC^0_3(N, M)$, an encoder $\mathrm{encode} : \{0,1\}^{N_0} \to \{0,1\}^N$, and a syntactic locality-$1$ decoder $\mathrm{decode} \in \NC^0_1(N, N_0)$ satisfying:
  \begin{itemize}[leftmargin=*,itemsep=1pt]
    \item $N \le \id{localOpt3StateBound}(s) = 60(s + 1)$ and $M \le \id{localOpt3ValBound}(s) = 100(s + 1)$;
    \item $\mathrm{decode}(\mathrm{encode}(x)) = x$ for all $x \in \{0,1\}^{N_0}$;
    \item for \emph{every} $X \in \{0,1\}^N$, unconditionally,
    \begin{equation}\label{eq:localopt-iff}
    \begin{aligned}
      V^\star(S^\star(X)) \lexle V^\star(X) \;\iff\; &X = \mathrm{encode}(\mathrm{decode}(X)) \\
      &\wedge\; V_0\bigl(S_0(\mathrm{decode}(X))\bigr) \lexle V_0\bigl(\mathrm{decode}(X)\bigr).
    \end{aligned}
    \end{equation}
  \end{itemize}
\end{enumerate}
\end{theorem}

\paragraph{Proof idea.}
For~(3a), maximizing an $\NC^0_2$ potential $V$ lexicographically from MSB $j = 0$ to LSB $j = M - 1$ maintains a satisfiable $2$-CNF $\Phi_j$ encoding the best achievable prefix of $V$: at step $j$, we compile $V_j(x) = 1$ to at most $3$ binary clauses (Lemma~\ref{lem:loc2-class}) and append them iff $\Phi_j \cup \mathrm{CNF}(V_j = 1)$ is satisfiable. For~(3b), to lower~\cite[Theorem~4.5]{liao2026} from locality~$4$ to locality~$3$, we replace the standard single-step gate check with a \emph{$2$-phase unary progress clock} $r = (p_1, q_1, \dots, p_g, q_g) \in \{0,1\}^{2g}$ and split every $\AND$ gate $i$ into a $3$-bit register $(u_i, v_i, w_i)$ with $u_i = p_i \wedge a_i$, $v_i = q_i \wedge b_i$, and $w_i = u_i \wedge v_i$. Each verification bit and each update bit then reads at most $3$ state bits.

\begin{proof}[Proof of Theorem~\ref{thm:main3}]
\textbf{Part~(3a).} Starting from $\Phi_0 = \emptyset$ (satisfied by $0^N$), \id{localOpt2Loop} processes $j = 0, \dots, M - 1$ in MSB-to-LSB order: if \id{gateTo2CNF}$(V_j, 1)$ returns $\mathrm{some}\,c_j$ and \id{solve2SAT}$(N, \Phi_j \cup c_j)$ is satisfiable, set $\Phi_{j+1} = \Phi_j \cup c_j$; otherwise set $\Phi_{j+1} = \Phi_j$. By induction on $j$ (\id{localOpt2Loop\_spec}): (i)~$\Phi_j$ has at most $3j \le 3M$ clauses and is satisfiable; (ii)~every $x$ satisfying $\Phi_j$ achieves $V_k(x) = 1$ whenever $c_k$ was added; and (iii)~for every $x \in \{0,1\}^N$ and every $y$ satisfying $\Phi_j$, the $j$-bit prefix of $V(x)$ is lexicographically $\le$ that of $V(y)$ (at the first bit $k < j$ where $V_k(x) \ne V_k(y)$, if $V_k(x) = 1$ and $V_k(y) = 0$ then $x$ satisfies $\Phi_k \cup c_k$, contradicting the rejection of $c_k$ by completeness of \id{solve2SAT}). Calling \id{solve2SAT} once on $\Phi_M$ returns $x^\star$ with $V(x) \lexle V(x^\star)$ for all $x \in \{0,1\}^N$, hence $V(S(x^\star)) \lexle V(x^\star)$ for every $S$, within $(M+1)(\id{sat2StepBound}(N, 3M) + 2) + 2$ steps (\id{solveLocalOpt2\_main}).

\textbf{Part~(3b).} Using Proposition~\ref{prop:compilers-totality}(1), compile the composed circuit $x \mapsto (S_0(x), \tau_{V_0}(S_0(x)))$ into a straight-line $\{\mathrm{IN}, \mathrm{CONST0}, \mathrm{CONST1}, \NOT, \AND\}$ program $H$ of length $g \le 1 + N_0 + 7|S_0| + 7|V_0|$, prepending a leading $\mathrm{CONST0}$ wire at index~$0$ so that $g \ge 1$ unconditionally (\id{buildLocalOptH\_spec}), while storing the $s_V = |V_0|$ native gate outputs of $V_0$ directly in $z \in \{0,1\}^{s_V}$ without re-compiling $V_0$. A state $X \in \{0,1\}^N$ consists of
\[\begin{aligned}
  X \;=\; \bigl(&x \in \{0,1\}^{N_0},\; z \in \{0,1\}^{s_V},\; r = (p_0, q_0, \dots, p_{g-1}, q_{g-1}) \in \{0,1\}^{2g}, \\
  &u \in \{0,1\}^g,\; v \in \{0,1\}^g,\; w \in \{0,1\}^g\bigr),
\end{aligned}\]
giving $N = N_0 + s_V + 5g \le 60(s + 1)$. Let $r_{\mathrm{last}} = q_{g-1}$ be the final clock bit. Define the syntactic $\NC^0_3$ successor $S^\star(X)$ as follows:
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item \emph{Commit on $r_{\mathrm{last}} = 1$, hold on $r_{\mathrm{last}} = 0$:} For every $j < N_0$, $x'_j = \mathrm{ite}(r_{\mathrm{last}}, w_{s_{\mathrm{out}}(j)}, x_j)$, and for every $k < s_V$, $z'_k = \mathrm{ite}(r_{\mathrm{last}}, w_{v_{\mathrm{wire}}(k)}, z_k)$ (locality~$3$).
  \item \emph{$2$-phase unary clock advance:} $r'_0 = \neg r_{\mathrm{last}}$ (locality~$1$) and $r'_k = r_{k-1} \wedge \neg r_{\mathrm{last}}$ for $1 \le k < 2g$ (locality~$2$). Thus whenever $r_{\mathrm{last}} = 1$, $r' = 0^{2g}$; whenever $r = 1^t 0^{2g-t}$ with $t < 2g$, $r' = 1^{t+1} 0^{2g-t-1}$.
  \item \emph{Gate work registers:} For $i \in \{0, \dots, g - 1\}$ with clock bits $p_i = r_{2i}$ and $q_i = r_{2i+1}$ (setting $u'_i = v'_i = 0$ on non-$\AND$ gates):
  \begin{itemize}[leftmargin=*,itemsep=1pt]
    \item $\mathrm{IN}(a)$: $w'_i = \neg r_{\mathrm{last}} \wedge p_i \wedge x_a$; \quad $\mathrm{CONST0}$: $w'_i = 0$; \quad $\mathrm{CONST1}$: $w'_i = \neg r_{\mathrm{last}} \wedge p_i$;
    \item $\NOT(a)$: $w'_i = \neg r_{\mathrm{last}} \wedge p_i \wedge \neg w_a$;
    \item $\AND(a, b)$ (necessarily $i > 0$, as wire $0$ is $\mathrm{CONST0}$): $u'_i = \neg r_{\mathrm{last}} \wedge r_{2i-1} \wedge w_a$, $v'_i = \neg r_{\mathrm{last}} \wedge p_i \wedge w_b$, $w'_i = \neg r_{\mathrm{last}} \wedge u_i \wedge w_b$ (all locality~$\le 3$).
  \end{itemize}
\end{itemize}
Define the syntactic $\NC^0_3$ lexicographic potential $V^\star(X)$ (width $M = (2g - 1) + 3g + s_V + M_0 + 2g \le 100(s + 1)$) as the big-endian concatenation of five blocks:
\[
  V^\star(X) \;=\; \mathsf{Prog}(r) \;\Vert\; \mathsf{Work}(x, u, v, w, r) \;\Vert\; \mathsf{Trace}(x, z) \;\Vert\; \mathsf{Val}(z) \;\Vert\; r,
\]
where: (1)~$\mathsf{Prog}(r)_k = (r_{k+1} \Rightarrow r_k)$ for $0 \le k < 2g - 1$ (locality~$2$, all-$1$ iff $r$ is a monotone prefix $1^t 0^{2g-t}$); (2)~$\mathsf{Work}$ has width $3g$ ordered MSB-to-LSB in topological order $i = 0, \dots, g - 1$ and within each wire $i$ in the exact triplet order (\id{loptGateWork}): bit $3i$ checks $[u_i = p_i \wedge w_a]$ for $\AND(a, b)$ (or $[\neg u_i]$ otherwise), bit $3i+1$ checks $[v_i = q_i \wedge w_b]$ for $\AND(a, b)$ (or $[\neg v_i]$ otherwise), and bit $3i+2$ checks $[w_i = u_i \wedge v_i]$ for $\AND(a, b)$ (or $[w_i = q_i \wedge \mathrm{val}_i]$ for $\mathrm{IN}/\mathrm{CONST1}/\NOT$, and $[\neg w_i]$ for $\mathrm{CONST0}$); (3)~$\mathsf{Trace}(x, z)$ checks each native fan-in-$2$ gate equation $z_k = \mathrm{op}_k(\mathrm{left}_k, \mathrm{right}_k)$ of $V_0$ directly on $(x, z)$ in locality~$3$ (\id{loptGateTrace}); (4)~$\mathsf{Val}(z)$ outputs the $M_0$ output wires of $V_0$ from $(x, z)$ (locality~$1$); and (5)~the tie-breaker suffix is $r$ itself (locality~$1$).

We verify~\eqref{eq:localopt-iff} by splitting on $r_{\mathrm{last}} \in \{0, 1\}$:
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item If $r_{\mathrm{last}} = 1$, then $r' = 0^{2g}$ and $u' = v' = w' = 0^g$, so $\mathsf{Prog}(r') = 1$ and $\mathsf{Work}(X') = 1$ automatically. Hence if $\mathsf{Prog}(r) \ne 1$ or $\mathsf{Work}(X) \ne 1$, $V^\star(S^\star(X)) >_{\mathrm{lex}} V^\star(X)$ strictly. If $\mathsf{Prog}(r) = \mathsf{Work}(X) = 1$, then $r = 1^{2g}$ and induction on $i$ yields $w = \tau_H(x)$, so committing $x' = S_0(x)$ and $z' = \tau_{V_0}(S_0(x))$ gives $\mathsf{Trace}(X') = 1$ and $\mathsf{Val}(z') = V_0(S_0(x))$. Thus if $\mathsf{Trace}(X) \ne 1$, $V^\star$ increases strictly; if $\mathsf{Trace}(X) = 1$ (so $X = \mathrm{encode}(x)$ and $\mathsf{Val}(z) = V_0(x)$), then since $r' = 0^{2g} \lexlt 1^{2g} = r$ (as $g \ge 1$), we obtain $V^\star(S^\star(X)) \lexle V^\star(X) \iff V_0(S_0(x)) \lexle V_0(x)$.
  \item If $r_{\mathrm{last}} = 0$, then $(x', z') = (x, z)$ so $\mathsf{Trace}$ and $\mathsf{Val}$ are unchanged. If $\mathsf{Prog}(r) \ne 1$, let $m$ be the smallest index with $\mathsf{Prog}(r)_m = 0$ (so $r_m = 0$ and $r_{m+1} = 1$, while $\mathsf{Prog}(r)_j = 1$ for all $j < m$). Since $r'_0 = 1$ and $r'_{k+1} = r_k$, we have $\mathsf{Prog}(r')_0 = (r_0 \Rightarrow 1) = 1$, $\mathsf{Prog}(r')_j = \mathsf{Prog}(r)_{j-1} = 1$ for every $0 < j < m$, and $\mathsf{Prog}(r')_m = (r_m \Rightarrow r_{m-1}) = 1 > 0 = \mathsf{Prog}(r)_m$ (for $m = 0$, $\mathsf{Prog}(r')_0 = 1 > 0$ directly), strictly increasing $\mathsf{Prog}$ (\id{prog\_strict\_of\_not\_allTrue}).

  Suppose now $r_{\mathrm{last}} = 0$ and $\mathsf{Prog}(r) = 1$, so $r = 1^t 0^{2g-t}$ ($t < 2g$) and $r' = 1^{t+1} 0^{2g-t-1}$ preserves $\mathsf{Prog}(r') = 1$. Fix any wire $i < g$ such that all preceding wires $c < i$ satisfy all three work checks on $X$ (\id{work\_prefix\_eval}). By induction on $c < i$, every wire $c < i$ with $q_c = 1$ already satisfies $w_c = \tau_H(x)_c$ and is preserved on $X'$ ($w'_c = w_c$). We claim (\id{work\_at\_next}) that on $X'$: (i)~bit $3i$ holds unconditionally; (ii)~bit $3i+1$ holds unconditionally; and (iii)~bit $3i+2$ holds whenever bit $3i$ held on $X$. For non-$\AND$ wires this is direct from $q'_i = p_i$ (and $w'_a = w_a$ whenever $p_i = 1 \implies q_a = 1$ by clock monotonicity $2a + 1 < 2i$). For $\AND(a, b)$ ($a, b < i$), $p'_i = r_{2i-1}$ and $q'_i = p_i$:
  \begin{enumerate}[leftmargin=*,itemsep=1pt]
    \item $u'_i = r_{2i-1} \wedge w_a = p'_i \wedge w'_a$ (if $r_{2i-1} = 0$, both sides are $0$; if $r_{2i-1} = 1$, monotonicity gives $q_a = 1$ since $2a + 1 \le 2i - 1$, so $w'_a = w_a$);
    \item $v'_i = p_i \wedge w_b = q'_i \wedge w'_b$ (if $p_i = 0$, both sides are $0$; if $p_i = 1$, monotonicity gives $q_b = 1$ since $2b + 1 \le 2i$, so $w'_b = w_b$);
    \item assuming bit $3i$ held on $X$ (i.e., $u_i = p_i \wedge w_a$), we have $w'_i = u_i \wedge w_b = p_i \wedge w_a \wedge w_b$, while $u'_i \wedge v'_i = (r_{2i-1} \wedge w_a) \wedge (p_i \wedge w_b) = p_i \wedge w_a \wedge w_b$ because $p_i = 1 \implies r_{2i-1} = 1$ by clock monotonicity.
  \end{enumerate}
  Consequently, if $\mathsf{Work}(X) = 1$, applying (i)--(iii) to every $i < g$ shows $\mathsf{Work}(X') = 1$ (\id{work\_step\_of\_allTrue}), and the tie-breaker suffix $r' >_{\mathrm{lex}} r$ strictly increases $V^\star$. If $\mathsf{Work}(X) \ne 1$, let $m^\star = 3i + \delta$ ($\delta \in \{0, 1, 2\}$) be the first MSB bit of $\mathsf{Work}(X)$ equal to~$0$. All triplets for $c < i$ hold on $X$ and remain $1$ on $X'$; by (i)--(iii), if $\delta = 0$ then bit $3i$ flips $0 \to 1$; if $\delta = 1$ then bit $3i$ remains $1$ and bit $3i+1$ flips $0 \to 1$; and if $\delta = 2$ then bit $3i$ held on $X$, so bits $3i, 3i+1$ remain $1$ while bit $3i+2$ flips $0 \to 1$. Thus $\mathsf{Work}(X') >_{\mathrm{lex}} \mathsf{Work}(X)$ strictly (\id{work\_strict\_of\_not\_allTrue}), so $V^\star(S^\star(X)) >_{\mathrm{lex}} V^\star(X)$.
\end{itemize}
Setting $\mathrm{decode}(X) = x \in \NC^0_1$ and $\mathrm{encode}(x) = (x, \tau_{V_0}(x), 1^{2g}, u(x), v(x), \tau_H(x))$ proves~\eqref{eq:localopt-iff} unconditionally (\id{reduceLocalOpt3\_valid}, \id{mainTheorem3b}).
\end{proof}

\section{Main Theorem 4: Locality-2 Pigeonhole Tractability and Complete-Basis \texorpdfstring{$\AC^0_1$-$\ITER$}{AC0\_1-Iter}}\label{sec:pigeon}

\begin{theorem}[Main Theorem~4, \id{mainTheorem4\_master}]\label{thm:main4}
There exist four computable polynomial-time solvers with certified unit-cost RAM step bounds:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item[\textup{(4a)}] \emph{($\NC^0_2$-$\COLLISION \in \FP$.)} For all $\ell < n$ and $C \in \NC^0_2(n, \ell)$, \id{solveCollision2}$(C)$ finds $x \ne y$ with $C(x) = C(y)$ in at most $\id{col2StepBound}(n, \ell) = O(n^3)$ steps.
  \item[\textup{(4b)}] \emph{($\NC^0_2$-$\PIGEON \in \FP$.)} For all $n \in \N$ and $C \in \NC^0_2(n, n)$, \id{solvePigeon2}$(C)$ finds either $x$ with $C(x) = 0^n$ or $x \ne y$ with $C(x) = C(y)$ in at most $\id{pig2StepBound}(n) = O(n^3)$ steps.
  \item[\textup{(4c)}] \emph{($\NC^0_2$-$\EMPTY \in \FP$.)} For all $n \in \N$, $C \in \NC^0_2(n, n)$, and $u \in \{0,1\}^n$, \id{solveEmpty2}$(C, u)$ finds $y \in \{0,1\}^n \setminus C(\{0,1\}^n \setminus \{u\})$ in at most $\id{emp2StepBound}(n) = O(n^3)$ steps.
  \item[\textup{(4d)}] \emph{(Complete-basis $\AC^0_1$-$\ITER \in \FP$.)} For every $n \in \N$ and every circuit $C \in \AC^0_1(n, n)$ over the basis $\{\AND, \OR, \NAND, \NOR\}$ satisfying $\mathrm{IterPromise}(C, u)$, the solver \id{solveIter1}$(C)$ finds a valid $\ITER$ solution in at most $(n+4)(|C| + n + 2) + 4 = O(n(n + |C|))$ steps (\id{iter1StepBound}).
\end{enumerate}
\end{theorem}

\paragraph{Proof idea.}
Parts~(4a)--(4c) all exploit Lemma~\ref{lem:loc2-class}: any locality-$2$ circuit with a constant or $3{:}1$ non-affine output gate can be reduced in dimension by fixing one or two variables until every remaining output gate is $\F_2$-affine, where Gauss--Jordan elimination (Proposition~\ref{prop:classical-engines}(2)) finishes immediately. Specifically, (4c) conjugates $u \mapsto 0^n$ and invokes the expanding $\NC^0_2$-$\AVOID$ recursion of Guruswami--Lyu--Wang~\cite{guruswami2022}, while (4b) maintains the non-surjectivity invariant $\exists y^\star \notin \operatorname{Im}(C)$ across dimension-$1$ restrictions using a single $2$-SAT query per non-affine gate. For~(4d), normalizing each $\{\AND, \OR, \NAND, \NOR\}$ gate splits the condition $C_i(x) \ne x_i$ into at most $|L_i| + 1$ partial assignments; extending each by $1$s on free bits yields the exact lexicographically largest non-fixed point $x^\star$, which is always an $\ITER$ solution.

\begin{proof}[Proof of Theorem~\ref{thm:main4}]
\textbf{Part~(4a) ($\NC^0_2$-$\COLLISION$).} Maintaining a partial fixing $\mathrm{fx}$ and free variable list $F$ with $|C| < |F|$ (initially $\ell < n$), \id{recCollision} scans the current locality-$2$ gates via Lemma~\ref{lem:loc2-class}:
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item If some output $g_i$ is constant, drop $g_i$; then $|C'| = |C| - 1 < |F|$ and any collision on $C'$ extends to $C$.
  \item If some output $g_i$ is $3{:}1$ non-affine on distinct $a, b \in F$ with minority input $(c_a, c_b)$ and majority output $v^\star$, fix $x_a = 1 - c_a$ (which forces $g_i \equiv v^\star$), drop $g_i$, and restrict all remaining gates by $x_a = 1 - c_a$. Both $|C|$ and $|F|$ drop by $1$, preserving $|C'| < |F'|$.
  \item If all remaining gates are $\F_2$-affine over $F$ with $|C| < |F|$, \id{f2Gauss} returns a nonzero $v \in \ker(A)$ (Proposition~\ref{prop:classical-engines}(2)), and lifting $0$ and $v$ by $\mathrm{fx}$ yields $x \ne y$ with $C(x) = C(y)$.
\end{itemize}
Induction on $|C|$ yields soundness and $\id{col2StepBound}(n, \ell)$ (\id{solveCollision2\_main}).

\textbf{Part~(4b) ($\NC^0_2$-$\PIGEON$).} First test $C(x) = 0^n$ via Lemma~\ref{lem:loc2-class} and \id{solve2SAT}; if satisfiable, return $\mathrm{zeroPreimage}(x)$. Otherwise $0^n \notin \operatorname{Im}(C)$, so the invariant ``$|C| = |F|$ and there exists $y^\star \in \{0,1\}^{|C|}$ not attained by any extension of $\mathrm{fx}$'' holds. In \id{recPigeon}:
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item If some gate $g_i$ is constant, dropping $g_i$ gives $|C'| = |F| - 1 < |F|$ and hands off directly to \id{recCollision}.
  \item If some gate $g_i$ is $3{:}1$ non-affine on $a, b \in F$ with minority input $(c_a, c_b)$ and majority value $v^\star$, construct $z_0$ extending $\mathrm{fx}$ with $(z_{0,a}, z_{0,b}) = (c_a, 1 - c_b)$ (so $g_i(z_0) = v^\star$) and let $t = C_{-i}(z_0)$. Test via \id{solve2SAT} whether there exists $x$ extending $\mathrm{fx} \cup \{x_a = 1 - c_a\}$ with $C_{-i}(x) = t$. If satisfiable, then $x_a = 1 - c_a \ne c_a = z_{0,a}$ and $g_i(x) = v^\star = g_i(z_0)$, so $(x, z_0)$ is a collision. If unsatisfiable, then $t$ is omitted by the restricted circuit $C' = C_{-i}|_{x_a = 1 - c_a}$ on $F' = F \setminus \{a\}$ ($|C'| = |F'| = |F| - 1$), restoring the invariant for recursion.
  \item If all remaining gates are $\F_2$-affine ($|C| = |F|$), non-surjectivity forces $\operatorname{rank}(A) < |F|$, so \id{f2Gauss} outputs a nonzero kernel vector $v \in \ker(A)$, yielding a collision $(x_0, x_1)$.
\end{itemize}
This yields soundness and $\id{pig2StepBound}(n) = O(n^3)$ (\id{solvePigeon2\_main}).

\textbf{Part~(4c) ($\NC^0_2$-$\EMPTY$).} First conjugate $C$ by $u$ (\id{conjLoc2}) so the excluded input becomes $0^n$ without changing $\operatorname{Im}(C(\{0,1\}^n \setminus \{u\}))$. Then \id{recAvoid} maintains $|C| \ge |F|$ (initially $n \ge n$) while avoiding $C(\{0,1\}^{|F|} \setminus \{0^{|F|}\})$ if $|C| = |F|$, or avoiding all of $\operatorname{Im}(C)$ once $|C| > |F|$ (crediting Guruswami--Lyu--Wang~\cite{guruswami2022} for the expanding $\NC^0_2$-$\AVOID$ step):
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item If $g_i \equiv c$ is constant, output $y$ with $y_i = 1 - c$ (omitted by every input).
  \item If $g_i$ is $3{:}1$ non-affine on $a, b \in F$ with minority input $(c_a, c_b)$ and majority value $v^\star$, commit $y_i = 1 - v^\star$. Any input $x$ achieving $g_i(x) = 1 - v^\star$ is forced to satisfy $(x_a, x_b) = (c_a, c_b)$. Restricting the remaining $|C| - 1$ gates by $(x_a, x_b) = (c_a, c_b)$ removes $2$ free variables and $1$ output, strictly increasing the stretch $|C'| - |F'| = |C| - |F| + 1 \ge 1$. By induction, \id{recAvoid} finds $y_{-i}$ missed by every assignment on $F \setminus \{a, b\}$, so $y$ is missed by all of $\{0,1\}^{|F|}$.
  \item If all remaining gates are $\F_2$-affine $A x \oplus b$ with $|C| \ge |F|$: if \id{f2Gauss} returns $o \notin \operatorname{Im}(A)$ (guaranteed whenever $|C| > |F|$ or $A$ is singular), then $y = o \oplus b \notin \operatorname{Im}(C)$; otherwise $|C| = |F|$ and $A$ is bijective, so $y = b = C(0^{|F|})$ is uniquely hit by $0^{|F|}$ and avoided by all $x \ne 0^{|F|}$.
\end{itemize}
This yields soundness and $\id{emp2StepBound}(n) = O(n^3)$ (\id{solveEmpty2\_main}).

\textbf{Part~(4d) (Complete-basis $\AC^0_1$-$\ITER$).} By De~Morgan normalization (\id{normAC0Gate}), every gate $C_i$ over $\{\AND, \OR, \NAND, \NOR\}$ has an ``all-agree'' value $a_i \in \{0,1\}$ and normalized literal list $\tilde{L}_i$ such that $C_i(x) = a_i \iff \forall (v, \beta) \in \tilde{L}_i,\; x_v = a_i \oplus \beta$ (handling empty lists vacously as $C_i \equiv a_i$ and contradictory literals cleanly). Hence $C_i(x) \ne x_i$ holds iff either:
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item \emph{Case~A:} $x_i = 1 - a_i$ and every $(v, \beta) \in \tilde{L}_i$ satisfies $x_v = a_i \oplus \beta$ (consistent iff the resulting partial assignment has no contradiction; \id{buildCaseAPartial}); or
  \item \emph{Case~B:} $x_i = a_i$ and some literal $(v, \beta) \in \tilde{L}_i$ is falsified, i.e., $x_v = (1 - a_i) \oplus \beta$ (consistent iff $v \ne i$ or $(1 - a_i) \oplus \beta = a_i$).
\end{itemize}
For each consistent partial assignment, filling all unconstrained bits with $1$ (\id{fillOnes}) produces the lexicographically largest bitstring extending it. Taking the lexicographic maximum $x^\star$ over all $\le |C| + n$ candidates across $i = 0, \dots, n - 1$ yields the exact lexicographically largest non-fixed point of $C$ (which exists by $\mathrm{IterPromise}(C, u)$, since $C(u) >_{\mathrm{lex}} u \implies C(u) \ne u$). Thus $C(x^\star) \ne x^\star$: either $C(x^\star) \lexlt x^\star$, or $C(x^\star) >_{\mathrm{lex}} x^\star$ and maximality of $x^\star$ forces $C(C(x^\star)) = C(x^\star)$. In either case $x^\star$ is a valid $\ITER$ solution, computed in at most $(n+4)(|C| + n + 2) + 4$ steps (\id{solveIter1\_main}).
\end{proof}

\section{Formal Verification Architecture, Witnesses, Scope, and Open Problems}\label{sec:formal}

\paragraph{Lean~4.36.0 + Mathlib4 kernel architecture.}
All results in Sections~\ref{sec:prelim}--\ref{sec:pigeon} are machine-checked in Lean~4.36.0~\cite{demoura2021} against pinned Mathlib4 \texttt{v4.36.0} (\texttt{fc4f59e577feb1a4...}) inside the standalone namespace \id{LowDepthTFNP} ($11$ strictly acyclic Lean~4.36 \texttt{module}-header declaration modules totaling $16{,}034$ lines plus a $25$-line thin root barrel \id{LowDepthTFNP.lean} $= 16{,}059$ lines, $414$ source theorems / $619$ non-internal kernel theorems / $3{,}836$ total kernel declarations, $0$ \texttt{sorry}, $0$ custom axioms, $0$ \texttt{native\_decide}, $0$ \texttt{noncomputable} definitions, $0$ \texttt{maxHeartbeats} overrides):
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item \emph{Proof-free human-auditable specification:} \id{LowDepthTFNP/Statement.lean} ($985$ lines, $48{,}328$ bytes, SHA-256 \texttt{ea42338a4870bca9b89ca627cba9d3f98440e34d1cf01bd60ab311942dc0e6aa}) imports only \id{Mathlib.Data.Finset.Card} and \id{Mathlib.Data.Fintype.BigOperators}, with zero local imports and zero proofs. Every top-level specification (\id{MainTheorem1Spec}--\id{MainTheorem4Spec}, \id{NVSuiteSpec}) is proved verbatim in \id{LowDepthTFNP/Master.lean}.
  \item \emph{Fail-closed multi-tier audit and independent replay:} \id{scripts/check\_axioms.lean} verifies Tier~0 standalone \texttt{.olean} isolation of \id{LowDepthTFNP.Statement}, Tier~1a/1b computability across $56$ definitions ($22$ computable executable solvers, Karp reducers, and headline specs inside $[\id{propext}, \id{Classical.choice}, \id{Quot.sound}]$; $34$ strictly choice-free evaluators, problem/validity predicates, and polynomial bounds inside $[\id{propext}, \id{Quot.sound}]$), Tier~2 across $54$ principal theorems spanning all $10$ proof modules, and Tier~3 extended source guards forbidding \texttt{unsafe}, \texttt{implemented\_by}, \texttt{extern}, \texttt{csimp}, \texttt{partial}, \texttt{initialize}, \texttt{run\_cmd}, \texttt{IO.}, \texttt{Lean.Elab}, \texttt{opaque}, \texttt{macro}, and \texttt{syntax}. \id{scripts/specification\_checks.lean} checks negative traps and zero-dimension edge cases with zero \texttt{IO.}, and CI replays all $11$ declaration modules sequentially via \texttt{lake env leanchecker -v}.
  \item \emph{Pure-stdlib Zero-Float Python verification:} The script \id{verify/\allowbreak verify\_low\_depth\_tfnp.py} (paired with \id{verify/test\_verify.py}, $6$ pytest checks, zero external runtime dependencies, zero floats, $\text{max\_abs\_error} = 0$) independently executes all seven solvers across randomized and all-affine stress suites, exhaustively verifies the $3$-bit bad eliminator, and simulates all three syntactic reductions on $\mathrm{NV1}$--$\mathrm{NV3}$. During preliminary conjecture exploration (not shipped as proof evidence), an external SMT solver (\texttt{Z3}) was used on small finite instances to falsify naive transition designs prior to Lean formalization.
\end{enumerate}

\paragraph{Adversarial non-vacuity witnesses ($\mathrm{NV1}$--$\mathrm{NV5}$, \id{nvSuite\_master}).}
To rule out vacuous quantification, \id{LowDepthTFNP/Witnesses.lean} verifies five concrete kernel instances bound directly to the exported reducers and solvers: ($\mathrm{NV1}$) $2$-bit $\EXACTEOL$ with double self-loop $11$ (rejected) vs.\ one-sided self-loop sink $10$ (preserved through \id{lowDepthReduceExactEOL2}); ($\mathrm{NV2}$) $2$-bit $\LEAF$ with duplicate proposals $A_0(00) = A_1(00) = 01$, self-loop $A_0(10) = 10$, port-$1$ leaf $u = 10$, solution $v = 00$, and $u^\star = 0^N$ via \id{lowDepthReduceLeaf2Zero}; ($\mathrm{NV3}$) $2$-bit $\LOCALOPT$ with optimal $10$, non-optimal $00$, and two distinct corrupted states decoding to $10$ (non-monotone $r$ and flipped trace bit $z_0$) both rejected by \id{lowDepthReduceLocalOpt3}; ($\mathrm{NV4}$) bijective-affine $(x_0 \oplus x_1, x_0)$ (returning \id{.zeroPreimage}) vs.\ non-affine $(\neg(x_0 \wedge x_1), x_0 \vee x_1)$ (returning \id{.collision}) alongside \id{solveEmpty2}; and ($\mathrm{NV5}$) complete-basis $\AC^0_1$-$\ITER$ combining empty $\NOR([])$ (constant~$1$) with contradictory $\AND([x_0, \neg x_0])$ (constant~$0$).

\paragraph{Modeling conventions and preserved open boundaries.}
As documented in \id{REVIEW\_GUIDE.md} Section~5, three modeling conventions merit explicit statement: (1)~all seven $\FP$ solvers carry machine-checked unit-cost RAM \id{Work.steps} certificates (realized via functional \id{List} structures in Lean, matching array-backed RAM step counts), whereas the three Karp-reduction compilers are explicit computable Lean definitions certifying polynomial \emph{output width} ($O(s^2)$, $O(L^2)$, $O(g)$), syntactic locality, and $\NC^0_1$ decoders without separate compiler \id{Work} runtime bounds; (2)~circuits are quantified universally per fixed dimension $(n, \ell, N, M)$ rather than formalizing Turing-machine uniformity or bit-length serialization of circuit descriptions; and (3)~the $\EXACTEOL$ pipeline uses the self-loop-equivalent predicates $[P_0(S_0(x)) = x]$ and $[S_0(P_0(x)) = x]$. Five open problems remain explicitly open and are not claimed:
\begin{enumerate}[leftmargin=*,itemsep=1pt]
  \item \emph{Locality-$3$ pigeonhole frontier:} Exact complexity of $\NC^0_3$-$\PIGEON$, $\NC^0_3$-$\EMPTY$, and $\NC^0_3$-$\COLLISION$ between our $\NC^0_2 \in \FP$ and~\cite{liao2026}'s $\NC^0_4$-hardness (mirroring the degree-$2$ randomized encoding barrier of~\cite{applebaum2006} and small-stretch $\NC^0_3$-$\AVOID$~\cite{guruswami2022}).
  \item \emph{$\AC^0$-$\COLLISION$ vs.\ $\PWPP$:} Explicitly noted open in~\cite[Section~5.2, p.~30]{liao2026}.
  \item \emph{Exact $\AC^0_d$ depth thresholds for $\ITER$ and $\EOPL$:} Between our complete-basis $\AC^0_1$-$\ITER \in \FP$ and~\cite[Theorems~4.3 and~4.8]{liao2026} ($d \ge 2/3$).
  \item \emph{Asymmetric locality for $\LOCALOPT$:} Whether $(k_S \le 2, k_V = 3)$ is already $\PLS$-complete between our $(\text{arbitrary}, 2) \in \FP$ and $(3, 3)$ $\PLS$-completeness.
  \item \emph{Linear vs.\ quadratic state width at locality~$2$:} Whether linear $O(s)$ state width (improving our space-time quadratic $O(s^2)$/$O(L^2)$ blowup) is achievable for syntactic $\NC^0_2$-$\EXACTEOL$ and $\NC^0_2$-$\LEAF$.
\end{enumerate}

\paragraph{AI-assistance and methodology disclosure.}
In the spirit of full scientific transparency, proof exploration, exact Python verification coding, Lean~4 formalization, and manuscript drafting were predominantly AI-assisted using Google Antigravity under the author's direction. The human author directed problem selection, soundness constraints, line-by-line auditing of \id{LowDepthTFNP/Statement.lean} against the rendered PDF of~\cite{liao2026}, prior-art attribution separating classical $2$-SAT, $\F_2$ linear algebra, range avoidance, randomized encodings, and $\LOCALEOL$ from our new sharp dichotomies, and explicit preservation of all five open boundaries. All mathematical theorems are independently machine-checked by the Lean~4.36.0 kernel against Mathlib4~\texttt{v4.36.0} with standard axioms only.

\end{document}